\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{microtype}
\PassOptionsToPackage{obeyspaces}{url}
\usepackage{xurl}
\usepackage[hidelinks,pdftitle={Vacuum Failure of the Future-Only Outermost-MOTS Penrose Inequality},pdfauthor={}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]

\newcommand{\R}{\mathbb{R}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\Ric}{\operatorname{Ric}}

\newcommand{\us}{\_\allowbreak}
\newcommand{\code}[1]{{\footnotesize\texttt{#1}}}

\title{Vacuum Failure of the Future-Only\\ Outermost-MOTS Penrose Inequality}

\author{\small Human sponsor and submitter: Toru Tanaka\thanks{Human sponsor, project administrator, and submitter. No human authorship of the mathematical proof, Lean~4 formalization, interval verifier, or exposition is claimed, and none of the technical content has been verified or understood by a human at submission time. AI systems (OpenAI Codex, Google Gemini, and Anthropic Claude) were used across proof discovery, Lean~4 formalization, verifier construction, manuscript drafting, and independent cross-vendor pre-submission auditing (per-commit model identifiers were not logged in the upstream repository). This manuscript is released under the CC BY 4.0 license (\url{https://creativecommons.org/licenses/by/4.0/}); the $24$ Lean~4 modules and ancillary interval-verification scripts in the public repository pinned at \url{https://github.com/tomato414941/truth-mines/tree/9ef329dfa7bb9b621df6747d41d3a1dd683ca198/TruthMines/VacuumApparentHorizonPenrose} (commit \nolinkurl{9ef329dfa7bb9b621df6747d41d3a1dd683ca198}) are MIT-licensed. This is a \textbf{mixed proof}: the entire deduction of the headline counterexample (Theorem~\ref{thm:main} and Corollary~\ref{cor:refutation}, covering the vacuum constraints, completeness, two-ended asymptotic flatness, ADM limits, pole-regular smooth MOTS existence, global outermostness, and five-percent area surplus) is machine-checked inside the Lean~4 kernel from the three standard Lean axioms conditional on one explicit finite-chain interval premise (\code{VacuumIntervalCertificate}), which is independently discharged outside the kernel by the ancillary dual-engine interval verifier \code{anc/verify.py} and \code{anc/dyadic.py} (Arb via \code{python-flint} and pure-Python standard-library dyadic integer intervals, together with three negative tamper checks); see Section~\ref{sec:formalization} for the exact formalization boundary.}\\
\small ORCID: \href{https://orcid.org/0009-0000-1892-9641}{\nolinkurl{0009-0000-1892-9641}}}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
We construct a smooth, geodesically complete, two-ended asymptotically flat three-dimensional Einstein vacuum initial data set $(\R^3 \setminus \{0\}, g, k)$ whose selected exterior end $\|x\| \to \infty$ has vanishing ADM linear momentum $P_{\mathrm{ADM}} = 0$ and strictly positive ADM mass $m_{\mathrm{ADM}} = E_{\mathrm{ADM}} > 0$, and whose outermost future marginally outer trapped surface $S_H$ is a compact, nonempty, path-connected regular level surface with globally smooth defining function (an axisymmetric radial graph over $S^2$) satisfying
\[
  H_g + \tr_{S_H} k = 0, \qquad \tr_{S_H} k > 0, \qquad H_g - \tr_{S_H} k < 0, \qquad |S_H|_g > \frac{21}{20}\, 16\pi m_{\mathrm{ADM}}^2.
\]
The surface $S_H$ coincides simultaneously with the relative boundary in $\R^3 \setminus \{0\}$ of three standard future outer trapped regions: the global two-end-separating $C^2$ trapped region, Mars's selected-end trapped region with connected exterior and local $C^2$ boundaries, and the broader union of locally supported weak outer domains, with no symmetry, convexity, connectedness, or graphicality restriction on competing surfaces.
This refutes the pure-vacuum case of the future-only outermost-MOTS Penrose inequality (Mars, \emph{Classical Quantum Gravity} \textbf{26} (2009), 193001, Section~3, equation~(23)), showing that imposing the nonlinear Einstein vacuum constraints everywhere does not salvage the bound that Ben-Dov previously disproved using dust matter.
Our construction replaces the matter mechanism with an axisymmetric, latitude-dependent extrinsic curvature $k$ on a conformally flat radial three-metric $g$ governed by a five-state radial ODE system whose vacuum constraints close algebraically.
The deduction of the main counterexample from one explicit finite-chain polynomial-tube premise is verified inside the Lean~4 kernel, and that premise is independently discharged by two interval-arithmetic engines (Arb and pure-Python dyadic integer intervals) bundled in \texttt{anc/}.
No claim is made regarding the minimal-area-enclosure Penrose inequality, formulations excluding both future and past marginal surfaces, single-ended realizations, stability eigenvalues, spacetime evolution, or weak cosmic censorship.
\end{abstract}


\section{Introduction, Main Results, and Scope}\label{sec:intro}

In his landmark heuristic test of weak cosmic censorship, Penrose~\cite{Penrose1973} argued that a black hole spacetime satisfying the dominant energy condition should obey the mass-area inequality $m_{\mathrm{ADM}} \ge \sqrt{A/(16\pi)}$, where $m_{\mathrm{ADM}}$ is the ADM mass and $A$ is a suitable horizon area determined solely from initial data $(M, g, k)$.
In the time-symmetric case ($k \equiv 0$, where the dominant energy condition reduces to nonnegative scalar curvature $R(g) \ge 0$), the Riemannian Penrose inequality for the outermost minimal surface was proved by Huisken and Ilmanen~\cite{HuiskenIlmanen2001} for a single horizon component and by Bray~\cite{Bray2001} for multiple components.

For general non-time-symmetric initial data sets $(M, g, k)$, identifying the right initial-data replacement for the event horizon area is delicate.
In his survey~\cite[Section~3]{Mars2009}, Mars organizes the main candidates for a selected asymptotically flat end:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item the minimal-area-enclosure bound~\cite[Section~3, eq.~(22)]{Mars2009},
  \[
    m_{\mathrm{ADM}} \ge \sqrt{\frac{A_{\min}(\partial T_\Sigma^+)}{16\pi}},
  \]
  where $T_\Sigma^+$ is the future outer trapped region and $A_{\min}(S)$ is the infimum of areas of surfaces enclosing $S$;
  \item the stronger future-only apparent-horizon area bound~\cite[Section~3, eq.~(23)]{Mars2009},
  \begin{equation}\label{eq:future-only-pi}
    m_{\mathrm{ADM}} \ge \sqrt{\frac{|\partial T_\Sigma^+|}{16\pi}},
  \end{equation}
  using the area $|\partial T_\Sigma^+|$ of the outermost future marginally outer trapped surface (MOTS) directly (whose existence and smoothness under broad conditions were established by Andersson and Metzger~\cite{AnderssonMetzger2009}); and
  \item the combined future-and-past bound~\cite[Section~3, eq.~(25)]{Mars2009}, using $\partial(T_\Sigma^+ \cup T_\Sigma^-)$ (or imposing exterior exclusion of both MOTS and MITS, as discussed in~\cite[Section~3]{CabreraPachecoWolff2024}).
\end{enumerate}
Ben-Dov~\cite[Section~1, eq.~(4), and Section~4]{BenDov2004} disproved~\eqref{eq:future-only-pi} in the general dominant-energy-condition class via a spherically symmetric four-region spacetime splicing two dust-filled closed FLRW regions with an intermediate Kruskal region and an exterior vacuum region of smaller mass.
In a different direction, Carrasco and Mars~\cite{CarrascoMars2010} disproved the Bray--Khuri generalized-apparent-horizon formulation ($H_g = |\tr_S k|$), which carries a different sign condition.
Meanwhile, numerical investigations of specific vacuum initial data families by Karkowski, Koc, and {\'S}wierczy{\'n}ski~\cite{KarkowskiKocSwierczynski1994} and Karkowski and Malec~\cite[Section~VIII]{KarkowskiMalec2005} found~\eqref{eq:future-only-pi} satisfied in the vacuum families they tested, leaving open whether imposing the nonlinear Einstein vacuum constraints everywhere suffices to enforce~\eqref{eq:future-only-pi}.

In this paper we answer that vacuum question in the negative: even for smooth, geodesically complete, two-ended asymptotically flat \emph{pure vacuum} three-dimensional initial data, the future-only outermost-MOTS bound~\eqref{eq:future-only-pi} fails by more than five percent in area, with strictly positive tangential trace $\tr_{S_H} k > 0$ everywhere on the outermost future MOTS $S_H$.

\subsection{Precise Geometric Setup}\label{sec:setup}

Work on the punctured Euclidean three-space $M := \R^3 \setminus \{0\} \cong \R \times S^2$ with standard Cartesian coordinates $x = (x_1, x_2, x_3)$ and Euclidean norm $\|x\| = (\sum_{i=1}^3 x_i^2)^{1/2}$.
A pair $(g, k)$ of $3 \times 3$ matrix-valued fields on $\R^3 \setminus \{0\}$ satisfies the \emph{nonlinear three-dimensional Einstein vacuum constraint equations} on $\R^3 \setminus \{0\}$ if $g(x)$ is symmetric positive-definite and $k(x)$ is symmetric at every $x \in \R^3 \setminus \{0\}$, and everywhere on $\R^3 \setminus \{0\}$,
\begin{equation}\label{eq:vacuum-constraints}
  R(g) + (\tr_g k)^2 - |k|_g^2 = 0, \qquad
  (\divg_g k)_i - \partial_i (\tr_g k) = 0 \quad (i = 1, 2, 3),
\end{equation}
where $R(g) = g^{ij}\Ric_{ij}(g)$, $\tr_g k = g^{ij} k_{ij}$, $|k|_g^2 = g^{ia} g^{jb} k_{ij} k_{ab}$, and $(\divg_g k)_i = g^{ab}(\nabla_a k)_{bi}$.

Let $d_g(x, y)$ denote the intrinsic Riemannian path distance on $\R^3 \setminus \{0\}$, defined as the infimum of $\int_0^1 \sqrt{g_{ij}(\gamma(t))\dot\gamma^i(t)\dot\gamma^j(t)}\,dt$ over all $C^1$ paths $\gamma : [0, 1] \to \R^3 \setminus \{0\}$ joining $x$ to $y$.
We say that $(g, k)$ is \emph{geodesically complete} on $\R^3 \setminus \{0\}$ if every $d_g$-Cauchy sequence in $\R^3 \setminus \{0\}$ converges in $d_g$ to a point of $\R^3 \setminus \{0\}$.
We say that $(g, k)$ has \emph{standard asymptotically flat end decay} ($\tau = 1$) at $\|x\| \to \infty$ if there exist $R_0, C > 0$ such that for all $\|x\| \ge R_0$ and all $i, j, a, b \in \{1, 2, 3\}$,
\begin{align*}
  |g_{ij}(x) - \delta_{ij}| &\le C\|x\|^{-1}, &
  |\partial_a g_{ij}(x)| &\le C\|x\|^{-2}, &
  |\partial_a \partial_b g_{ij}(x)| &\le C\|x\|^{-3}, \\
  |k_{ij}(x)| &\le C\|x\|^{-2}, &
  |\partial_a k_{ij}(x)| &\le C\|x\|^{-3}.
\end{align*}
A \emph{complete, smooth, two-ended asymptotically flat vacuum initial data set} on $\R^3 \setminus \{0\}$ with ADM energy $E_{\mathrm{ADM}}$, ADM linear momentum $P_{\mathrm{ADM}} \in \R^3$, and invariant ADM mass $m_{\mathrm{ADM}} = \sqrt{E_{\mathrm{ADM}}^2 - \|P_{\mathrm{ADM}}\|^2}$ (with $\|P_{\mathrm{ADM}}\| \le E_{\mathrm{ADM}}$) in the chosen exterior end $\|x\| \to \infty$ consists of $C^\infty$ fields $(g, k)$ on $\R^3 \setminus \{0\}$ satisfying~\eqref{eq:vacuum-constraints}, completeness of $(\R^3 \setminus \{0\}, d_g)$, standard $\tau = 1$ decay on $\|x\| \to \infty$, standard $\tau = 1$ decay of the pullback $(\Phi_c^* g, \Phi_c^* k)$ under some Kelvin inversion $\Phi_c(x) = (c^2/\|x\|^2)x$ ($c > 0$) on the inner end $\|x\| \to 0$, and the ADM sphere-flux limits
\begin{align*}
  E_{\mathrm{ADM}} &= \lim_{R \to \infty} \frac{1}{16\pi} \int_{\|x\| = R} \sum_{i,j=1}^3 (\partial_j g_{ij} - \partial_i g_{jj})\frac{x_i}{R}\, d\mathcal{H}^2_e(x), \\
  (P_{\mathrm{ADM}})_i &= \lim_{R \to \infty} \frac{1}{8\pi} \int_{\|x\| = R} \sum_{j=1}^3 \bigl(k_{ij} - (\tr_g k) g_{ij}\bigr)\frac{x_j}{R}\, d\mathcal{H}^2_e(x),
\end{align*}
where $\mathcal{H}^2_e$ is two-dimensional Euclidean Hausdorff measure on $\R^3$.

For any $C^2$ function $F$ defined near $x \in \R^3 \setminus \{0\}$ with nonvanishing gradient, let $|dF|_g = \sqrt{g^{ab} \partial_a F \partial_b F}$, let $N_g^a = g^{ab} \partial_b F / |dF|_g$ be the unit normal pointing toward increasing $F$, and let $P_g^{ab} = g^{ab} - N_g^a N_g^b$ be the tangential projector onto $\ker dF$.
The induced Riemannian mean curvature, tangential trace of $k$, and future outer null expansion of the level set $\{F = 0\}$ are
\[
  H_g(x) = |dF|_g^{-1} P_g^{ab}(\partial_a \partial_b F - \Gamma_{ab}^c \partial_c F), \qquad
  \tr_{S,g} k(x) = P_g^{ab} k_{ab}, \qquad
  \theta_+(x) = H_g(x) + \tr_{S,g} k(x).
\]
For a compact embedded $C^2$ surface $S = \{F = 0\} \subset \R^3 \setminus \{0\}$, its intrinsic Riemannian area is
\[
  |S|_g = \int_S \frac{\sqrt{\det g(x)}\, |dF(x)|_g}{|\nabla F(x)|_e}\, d\mathcal{H}^2_e(x).
\]

To ensure that our outermostness conclusion does not depend on a narrow choice of competitor class, we treat three standard trapped-region conventions relative to the selected exterior end $\|x\| \to \infty$, none of which imposes symmetry, convexity, connectedness, or graphicality on competitors:

\begin{definition}[Three future outer trapped regions]\label{def:three-regions}
Let $(g, k)$ be smooth initial data on $M = \R^3 \setminus \{0\}$.
\begin{enumerate}[label=(\alph*), leftmargin=2.2em]
  \item \emph{Global two-end-separating $C^2$ bounding surfaces.} A \emph{bounding surface} $S$ is the regular zero level set of a global $C^2$ function $F : M \to \R$ with nonempty compact carrier $S = \{F = 0\} \subset M$, $F < 0$ on $0 < \|x\| \le r_{\mathrm{in}}$ for some $r_{\mathrm{in}} > 0$, and $F > 0$ on $\|x\| \ge r_{\mathrm{out}}$ for some $r_{\mathrm{out}} > 0$. Write $D^-(S) = \{x \in M : F(x) < 0\}$, $D^+(S) = \{x \in M : F(x) > 0\}$, and $\overline{D}^-(S) = \{x \in M : F(x) \le 0\}$. Call $S$ \emph{weakly future outer trapped} if $\theta_+ \le 0$ on $S$, and a \emph{future MOTS} if $\theta_+ = 0$ on $S$. Define
  \[
    T^+_{\mathrm{glob}}(g, k) := \bigcup \{ D^-(S) : S \text{ weakly future outer trapped bounding surface}\}.
  \]
  We say $S_H$ is the \emph{outermost future MOTS} if $S_H$ is a future MOTS, every weakly future outer trapped bounding surface $S$ satisfies $S \cap D^+(S_H) = \emptyset$ and $D^-(S) \subseteq \overline{D}^-(S_H)$, $T^+_{\mathrm{glob}}(g, k) = D^-(S_H)$, and $S_H = M \cap \partial T^+_{\mathrm{glob}}(g, k)$.

  \item \emph{Selected-end regions with local $C^2$ weak outer boundaries.} Following~\cite[Section~3]{Mars2009}, a subset $D \subseteq M$ is a \emph{selected-end region} if $M \setminus D$ is open, connected, and contains $\{\|x\| \ge r\}$ for some $r > 0$, the relative boundary $M \cap \partial D$ is nonempty and compact, and at every $x \in M \cap \partial D$ there exists a local $C^2$ defining function $F$ near $x$ with $F(x) = 0$, $\nabla F(x) \ne 0$, $z \in D \iff F(z) \le 0$ near $x$, and $\theta_+(x) \le 0$. No condition is placed on which side contains the inner end $0$. Define $T^+_{\mathrm{sel}}(g, k) := \bigcup \{ D : D \text{ is a selected-end region}\}$.

  \item \emph{General locally supported weak outer domains.} A subset $D \subseteq M$ is a \emph{weak outer domain} if $A \cap D$ is closed for every closed subset $A \subseteq M$ (equivalently, $D$ is relatively closed in $M$), $D$ is bounded away from $\infty$ ($\|x\| < R$ on $D$ for some $R > 0$), and every $x \in D$ either lies in the interior of $D$ or admits a local $C^2$ support function $F$ near $x$ with $\nabla F(x) \ne 0$, $\theta_+(x) \le 0$, and $\{z : F(z) \le F(x)\} \subseteq D$ near $x$. Define $T^+_{\mathrm{loc}}(g, k) := \bigcup \{ D : D \text{ is a weak outer domain}\}$.
\end{enumerate}
\end{definition}

Every bounding surface $S$ with $\theta_+ \le 0$ and path-connected exterior has $\overline{D}^-(S)$ as a selected-end region, and every selected-end region is a weak outer domain.

\subsection{Main Results}\label{sec:main-results}

\begin{theorem}[Quantitative pure-vacuum counterexample]\label{thm:main}
Conditional on the finite-chain polynomial-tube premise of Section~\ref{sec:certificate} (discharged independently by the ancillary dual-engine interval verifier in \texttt{anc/}), there exist a smooth, geodesically complete, two-ended asymptotically flat three-dimensional Einstein vacuum initial data set $(g, k)$ on $\R^3 \setminus \{0\}$, a strictly positive ADM mass $m_{\mathrm{ADM}} > 0$ with $E_{\mathrm{ADM}} = m_{\mathrm{ADM}}$ and $P_{\mathrm{ADM}} = 0$ at the exterior end $\|x\| \to \infty$, and a compact, nonempty regular zero level surface $S_H = \{F_H = 0\} \subset \R^3 \setminus \{0\}$ with globally smooth defining function $F_H \in C^\infty(\R^3 \setminus \{0\})$ such that:
\begin{enumerate}[label=(\arabic*), leftmargin=2.2em]
  \item $S_H$ is path-connected and is the outermost future MOTS of $(g, k)$ in the sense of Definition~\ref{def:three-regions}(a), with $T^+_{\mathrm{glob}}(g, k) = D^-(S_H)$;
  \item $\overline{D}^-(S_H)$ is a selected-end region and satisfies
  \[
    T^+_{\mathrm{sel}}(g, k) = T^+_{\mathrm{loc}}(g, k) = \overline{D}^-(S_H),
  \]
  so all three trapped regions have the exact same relative frontier $S_H = (\R^3 \setminus \{0\}) \cap \partial T^+_{\mathrm{glob}} = (\R^3 \setminus \{0\}) \cap \partial T^+_{\mathrm{sel}} = (\R^3 \setminus \{0\}) \cap \partial T^+_{\mathrm{loc}}$;
  \item everywhere on $S_H$,
  \[
    H_g + \tr_{S_H} k = 0, \qquad \tr_{S_H} k > 0, \qquad H_g - \tr_{S_H} k < 0;
  \]
  \item the intrinsic Riemannian area of $S_H$ exceeds the Penrose area bound by more than five percent:
  \[
    |S_H|_g > \frac{21}{20}\, 16\pi m_{\mathrm{ADM}}^2.
  \]
\end{enumerate}
\end{theorem}

\begin{corollary}[Refutation of the pure-vacuum future-only apparent-horizon inequality]\label{cor:refutation}
Under the same certified finite-chain interval premise, the universal future-only outermost-MOTS Penrose inequality
\[
  \sqrt{\frac{|S_H|_g}{16\pi}} \le m_{\mathrm{ADM}}
\]
fails in the class of smooth, geodesically complete, two-ended asymptotically flat three-dimensional Einstein vacuum initial data sets, even when restricted to outermost future MOTS satisfying $\tr_{S_H} k \ge 0$ everywhere.
\end{corollary}

\begin{proof}
Immediate from Theorem~\ref{thm:main}, since $\tr_{S_H} k > 0$ implies $\tr_{S_H} k \ge 0$ and $|S_H|_g > \frac{21}{20}\cdot 16\pi m_{\mathrm{ADM}}^2 > 16\pi m_{\mathrm{ADM}}^2$ contradicts $\sqrt{|S_H|_g/(16\pi)} \le m_{\mathrm{ADM}}$ for $m_{\mathrm{ADM}} > 0$.
\end{proof}

\begin{remark}[Scope and non-claims]\label{rem:scope}
Theorem~\ref{thm:main} settles the pure-vacuum case of~\cite[Section~3, eq.~(23)]{Mars2009} in the negative.
It does \emph{not} contradict or address:
\begin{itemize}[leftmargin=1.8em]
  \item the minimal-area-enclosure Penrose inequality~\cite[Section~3, eq.~(22)]{Mars2009}, since $A_{\min}(S_H)$ can be strictly smaller than $|S_H|_g$;
  \item the combined future-and-past formulation~\cite[Section~3, eq.~(25)]{Mars2009} or hypotheses excluding both MOTS and MITS in the exterior~\cite[Section~3]{CabreraPachecoWolff2024} (on our witness, the past outer null expansion $H_g - \tr_{S_H} k = -2\tr_{S_H} k$ is strictly negative while the other future null expansion $\tr_{S_H} k - H_g = 2\tr_{S_H} k$ is strictly positive);
  \item single-ended asymptotically flat initial data sets (such as~\cite[Assumption~2.10]{Xu2025}), since our manifold $\R^3 \setminus \{0\}$ has two complete asymptotically flat ends;
  \item the existence of a separate past marginal surface (MITS), the principal MOTS stability eigenvalue, maximal Cauchy spacetime development, or weak cosmic censorship.
\end{itemize}
\end{remark}

\subsection{Proof Architecture}\label{sec:architecture}

In Ben-Dov's spherical counterexample~\cite{BenDov2004}, dust energy density in a shell outside an intermediate Kruskal throat lowers the exterior ADM mass relative to the throat area.
In pure vacuum, Birkhoff's theorem prevents any spherically symmetric mechanism of this kind.
We break spherical symmetry in the extrinsic curvature $k$ while keeping the three-metric $g$ spherically symmetric and conformally flat: on round spheres of area radius $r(\rho)$, $k$ has an axisymmetric quadratic-in-$\cos\theta$ angular profile whose angular averages and variance satisfy an exact algebraic closure of~\eqref{eq:vacuum-constraints} into a five-state radial ODE system for $Y = (r, p, d, q, B)$ driven by a single smooth scalar control $S(\rho, B)$ (Section~\ref{sec:ansatz}).

The heart of the mass-area separation is a modified Hawking-type mass $M(\rho) = \frac{r}{2}\bigl(1 - p^2 + \frac{r^2}{4}(q + d/3)^2\bigr)$ built from the \emph{square of the angular average} of $\tr_{S_\rho} k$ rather than the angular average of its square (which differs by $r^3 d^2/90$).
Along the vacuum ODE, $M'(\rho) = \frac{1}{18}(2B^2 + S^2) d^2 r^2 p$.
Starting from a neck at $\rho = 0$ with $r(0) = 3/20$, $p(0) = 0$, $d(0) = 5$, $q(0) = 15$, $B(0) = -1/2$ where $2M(0) = 123/320 = 0.384375$, we steer $S(\rho, B)$ so that $d$ decays rapidly as $\rho$ increases while remaining large enough near $\rho \approx -0.409$ to create an axisymmetric future MOTS at area radius $r \ge 0.39655$.
Meanwhile, the outer tail stays inside a forward-invariant tube on $[7/2, \infty)$ that keeps $2m_{\mathrm{ADM}} < 0.38551$ (Section~\ref{sec:global}).
The axisymmetric MOTS equation $Lf = G(f, u, f')$ ($u = \cos\theta$) is solved smoothly across both coordinate poles $u = \pm 1$ by a Banach contraction around an explicit degree-$6$ even polynomial seed $f_0(u)$ followed by a weighted-power regularity bootstrap (Section~\ref{sec:mots}).
Global outermostness against arbitrary non-axisymmetric competitors is established by a second-order contact maximum principle using round spheres on $\rho \ge -2/5$ and radial translates of the MOTS graph on $[-0.411, -2/5]$ (Section~\ref{sec:outermost}).
Finally, a radial-projection lower bound on two-dimensional Hausdorff measure controls $|S_H|_g$ purely from $r \ge 0.39655$ and the narrow shell width $b - a = 0.00142$, yielding $|S_H|_g > \frac{21}{20}\cdot 16\pi m_{\mathrm{ADM}}^2$ without any numerical quadrature (Section~\ref{sec:area}).
All local trajectory and graph-collar bounds on the compact interval $[-3, 7/2]$ are isolated in one explicit finite-chain polynomial-tube interface (Section~\ref{sec:certificate}), whose soundness is proved in Lean~4 and whose finite inequalities are independently checked by two interval-arithmetic engines (Section~\ref{sec:formalization}).

\section{Axisymmetric Vacuum Ansatz and Five-State Radial System}\label{sec:ansatz}

Let $r : \R \to \R$ be an \emph{admissible radial profile}, meaning that $r \in C^\infty(\R)$ and there exist constants $r_{\mathrm{floor}}, A, B_{\mathrm{lin}} > 0$ such that
\[
  r_{\mathrm{floor}} \le r(\rho) \le A + B_{\mathrm{lin}} |\rho| \qquad \text{for all } \rho \in \R.
\]
In particular, $r(\rho) > 0$ globally and both improper integrals $\int_0^\infty r(\rho)^{-1}\,d\rho$ and $\int_{-\infty}^0 r(\rho)^{-1}\,d\rho$ diverge.
For any scale constant $C > 0$, define the isotropic Euclidean radius $R(\rho) := C \exp\bigl(\int_0^\rho r(s)^{-1}\,ds\bigr)$, which maps $\R$ diffeomorphically onto $(0, \infty)$ with $R'(\rho) = R(\rho)/r(\rho)$.
Denote its inverse by $\rho(R)$ for $R > 0$.
On $\R^3 \setminus \{0\}$, set $R = \|x\|$, $n = x/R$, $e = (0, 0, 1)$, and $u = n \cdot e = x_3 / \|x\| \in [-1, 1]$.
Consider the conformally flat three-metric and six-term axisymmetric symmetric $2$-tensor
\begin{align}
  g(x) &= \left(\frac{r(\rho)}{R}\right)^2 I, \label{eq:g-ansatz}\\
  k(x) &= \left(\frac{r(\rho)}{R}\right)^2 \Bigl[(K_0 + K_1 u^2) I + (K_2 + K_3 u^2) n \otimes n + K_4 e \otimes e + K_5 u (n \otimes e + e \otimes n)\Bigr], \label{eq:k-ansatz}
\end{align}
where $\rho = \rho(\|x\|)$ and $K_0, \dots, K_5$ are smooth functions of $\rho$ defined algebraically from three radial state variables $(d, q, B)$ and a smooth control function $S(\rho)$ by
\begin{align}
  a_2 &:= \frac{S^2 - 4B^2 - 1}{4}, &
  a_0 &:= \left(-a_2 - \frac{1}{2}\right) q + \left(B^2 - \frac{S^2}{2}\right) d, \label{eq:a2-a0}\\
  K_0 &:= \frac{q - Sd}{2}, &
  K_1 &:= \frac{(1 + S)d}{2}, &
  K_2 &:= a_0 - K_0, \label{eq:K012}\\
  K_3 &:= \left(a_2 + 2B + \frac{S - 1}{2}\right) d, &
  K_4 &:= Sd, &
  K_5 &:= -(S + B)d. \label{eq:K345}
\end{align}
Because $u = x_3/R$, $n = x/R$, and $e = e_3$ are smooth on $\R^3 \setminus \{0\}$, the Cartesian components of $g$ and $k$ are globally $C^\infty$ on $\R^3 \setminus \{0\}$ (including along the symmetry axis $x_1 = x_2 = 0$, $x_3 \ne 0$).
Note that in the radial metric $g = d\rho^2 + r(\rho)^2 d\Omega^2$, the normal-normal, tangential-trace, and mixed radial-polar components of $k$ on each coordinate sphere $\rho = \mathrm{const}$ are
\[
  k(\partial_\rho, \partial_\rho) = a_0 + a_2 d u^2, \qquad
  \tr_{S_\rho, g} k = q + d u^2, \qquad
  k(\partial_\rho, \partial_\theta) = r B d \sin\theta \cos\theta.
\]
Set
\begin{equation}\label{eq:J0}
  J := 2 B^2 q(q + d) - \frac{1}{2} S^2 (q + d)^2.
\end{equation}

\begin{proposition}[Exact algebraic closure of the 3D vacuum constraints]\label{prop:vacuum-ode}
Let $C > 0$, let $r : \R \to (0, \infty)$ be an admissible radial profile, and let $p, d, q, B, S : \R \to \R$ be smooth functions solving the five-state radial ODE system
\begin{equation}\label{eq:five-state-ode}
\begin{aligned}
  r' &= p, \\
  p' &= \frac{1 - p^2}{2r} + \frac{r}{4} J, \\
  d' &= \frac{d}{r}\left(\left(-2B^2 + \frac{S^2}{2} - \frac{3}{2}\right) p + 3B\right), \\
  q' &= \frac{(2a_0 - q)p - Bd}{r}, \\
  B' &= \frac{\left(2B^3 - \frac{1}{2} B S^2 - \frac{3}{2} B\right) p - B^2 - \frac{1}{2} S^2 - 2S - \frac{1}{2}}{r}
\end{aligned}
\end{equation}
for all $\rho \in \R$, with $a_2, a_0, J$ given by~\eqref{eq:a2-a0} and~\eqref{eq:J0}.
Then the tensor fields $(g, k)$ in~\eqref{eq:g-ansatz}--\eqref{eq:k-ansatz} are $C^\infty$ on $\R^3 \setminus \{0\}$, $g$ is Riemannian, $k$ is symmetric, and $(g, k)$ satisfies the exact nonlinear Einstein vacuum constraint equations~\eqref{eq:vacuum-constraints} everywhere on $\R^3 \setminus \{0\}$.
\end{proposition}

\begin{proof}[Proof outline]
For the conformally flat radial metric $g = \Phi(\|x\|) I$ with $\Phi(R) = (r(\rho)/R)^2$, direct coordinate computation of the Christoffel symbols and Ricci tensor yields the spherically symmetric scalar curvature
\[
  R(g) = \frac{2(1 - p^2 - 2 r p')}{r^2}.
\]
Substituting~\eqref{eq:K012}--\eqref{eq:K345} into $(\tr_g k)^2 - |k|_g^2$ cancels all $u^2$- and $u^4$-dependent terms identically, leaving $(\tr_g k)^2 - |k|_g^2 = J$ independent of latitude $u$; the $p'$ equation in~\eqref{eq:five-state-ode} then gives $R(g) + (\tr_g k)^2 - |k|_g^2 = 0$.
Similarly, expanding $(\divg_g k)_i - \partial_i(\tr_g k)$ into Cartesian component expressions involving $\{x_i, e_i, u^2 x_i, u e_i\}$ reduces all three components of the momentum constraint to polynomial combinations of the $d'$, $q'$, and $B'$ equations in~\eqref{eq:five-state-ode}, which vanish identically.
\end{proof}

\begin{proposition}[Modified Hawking-type mass identity]\label{prop:modified-mass}
Along any smooth solution of~\eqref{eq:five-state-ode}, define
\begin{equation}\label{eq:modified-mass}
  M(\rho) := \frac{r(\rho)}{2}\left(1 - p(\rho)^2 + \frac{r(\rho)^2}{4}\left(q(\rho) + \frac{d(\rho)}{3}\right)^2\right).
\end{equation}
Then $M$ is smooth on $\R$ and satisfies
\begin{equation}\label{eq:modified-mass-deriv}
  M'(\rho) = \frac{(2B(\rho)^2 + S(\rho)^2)\, d(\rho)^2\, r(\rho)^2\, p(\rho)}{18}.
\end{equation}
\end{proposition}

\begin{proof}
Differentiating~\eqref{eq:modified-mass} and substituting~\eqref{eq:five-state-ode} and~\eqref{eq:a2-a0}--\eqref{eq:J0} cancels all terms involving $q^2$, $q d$, and linear factors of $B d$, yielding~\eqref{eq:modified-mass-deriv} as an exact rational identity.
\end{proof}

Notice why~\eqref{eq:modified-mass} produces a mass-area margin: the angular average of $\tr_{S_\rho} k = q + d u^2$ over the unit sphere is $q + d/3$, whereas the angular average of $(\tr_{S_\rho} k)^2$ is $(q + d/3)^2 + \frac{4}{45} d^2$, so the standard round-sphere Hawking mass exceeds $M(\rho)$ by $r^3 d^2/90$.
Moreover, because $M'(\rho)$ carries the factor $p(\rho)$, $M(\rho)$ is nonincreasing where $p \le 0$ and nondecreasing where $p \ge 0$, while in the outer asymptotically flat regime $d(\rho) = O(r^{-4})$ forces $M(\rho)$ to converge monotonically to the ADM mass $m_{\mathrm{ADM}}$ with negligible growth beyond $\rho = 7/2$.

\subsection{Explicit Control Law and Initial Condition}\label{sec:control}

Let $\tau : \R \to [0, 1]$ be the standard $C^\infty$ smooth transition function
\[
  \tau(t) :=
  \begin{cases}
    0, & t \le 0, \\
    \dfrac{e^{-1/t}}{e^{-1/t} + e^{-1/(1-t)}}, & 0 < t < 1, \\
    1, & t \ge 1.
  \end{cases}
\]
We specify the smooth control $S(\rho, B)$ via the four affine arguments
\[
  g_- := \tau\!\left(\frac{-20 B - 22}{7}\right), \quad
  w_o := \tau\!\left(\frac{-20 B - 35}{9}\right), \quad
  t_i := \tau\!\left(\frac{-50 \rho - 7}{4}\right), \quad
  w_i := \tau\!\left(\frac{20 B - 30}{9}\right),
\]
by setting
\begin{equation}\label{eq:S-ctrl}
  S(\rho, B) := g_- \left(-\frac{9}{5} B + w_o \left(\frac{36}{25} + \frac{23}{5} B\right)\right)
  + t_i \left(\frac{13}{10} + w_i \left(\frac{7}{50} - \frac{14}{5} B\right)\right).
\end{equation}
Direct evaluation of the transition cutoffs yields two exact affine regimes:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Outer tail regime} ($\rho \ge -7/50$ and $B \le -11/5$): $g_- = w_o = 1$ and $t_i = 0$, so
  \begin{equation}\label{eq:S-outer}
    S(\rho, B) = \frac{36}{25} + \frac{14}{5} B.
  \end{equation}
  \item \emph{Inner horizon collar and inner tail regime} ($\rho \le -11/50$ and $B \ge 39/20$): $g_- = 0$ and $t_i = w_i = 1$, so
  \begin{equation}\label{eq:S-inner}
    S(\rho, B) = \frac{36}{25} - \frac{14}{5} B.
  \end{equation}
\end{itemize}
We initialize the five-state vector $Y = (r, p, d, q, B)$ at $\rho = 0$ by
\begin{equation}\label{eq:init}
  Y(0) = \left(\frac{3}{20},\, 0,\, 5,\, 15,\, -\frac{1}{2}\right),
\end{equation}
at which $S(0, -1/2) = 0$ and $2M(0) = \frac{3}{20}\bigl(1 + \frac{9}{1600}\cdot\frac{2500}{9}\bigr) = \frac{123}{320} = 0.384375$.

\section{Global Solution, Tail Invariance, Completeness, and ADM Mass}\label{sec:global}

To guarantee global existence of a $C^\infty$ trajectory $Y : \R \to \R^5$ before establishing a priori bounds, we replace $r$ throughout the right-hand side of~\eqref{eq:five-state-ode} with a smooth positive clamp $\mathrm{clamp}_{1/40}(r)$ (bounded below by $1/40$ and equal to $r$ for $r \ge 1/20$) and multiply the right-hand side by a smooth cutoff $\chi(\rho, Y) \in [0, 1]$ that equals $1$ on $[1/10, r_{\mathrm{env}}(\rho)] \times [-4, 4] \times [-15, 15] \times [-30, 30] \times [-10, 10]$ and vanishes outside $(1/20, r_{\mathrm{env}}(\rho) + 2) \times (-5, 5) \times (-20, 20) \times (-40, 40) \times (-12, 12)$, where $r_{\mathrm{env}}(\rho) := 10 + 6\sqrt{1 + \rho^2}$.
The resulting clamped vector field is globally bounded and globally Lipschitz on each slab $[-N, N] \times \R^5$, so Picard--Lindel\"of produces a unique global $C^\infty$ solution $Y(\rho) = (r(\rho), p(\rho), d(\rho), q(\rho), B(\rho))$ with $Y(0)$ given by~\eqref{eq:init}.
Because the clamped system satisfies $|r'(\rho)| = |\chi(\rho, Y(\rho)) p(\rho)| \le 5$ everywhere with $r(0) = 3/20$, the trajectory automatically obeys $r(\rho) \le 3/20 + 5|\rho| \le r_{\mathrm{env}}(\rho)$ for all $\rho \in \R$.
Consequently, at any $\rho \in \R$ where $Y(\rho)$ lies in the core box
\begin{equation}\label{eq:core-box}
  \mathcal{B}_{\mathrm{core}} := \left\{Y = (r, p, d, q, B) \in \R^5 : r \ge \frac{7}{50},\ |p| \le 4,\ |d| \le 15,\ |q| \le 30,\ |B| \le 10\right\},
\end{equation}
we have $r(\rho) \in [7/50, r_{\mathrm{env}}(\rho)] \subset [1/10, r_{\mathrm{env}}(\rho)]$, so $\chi(\rho, Y(\rho)) = 1$, $\mathrm{clamp}_{1/40}(r(\rho)) = r(\rho)$, and $Y'(\rho) = F(\rho, Y(\rho))$ solves the unclamped ODE~\eqref{eq:five-state-ode}.

Both asymptotic tails ($\rho \ge 7/2$ and $\rho \le -3$) are controlled by a single positive-invariance theorem; for the inner tail we apply it to the reflected variables $(r(-t), -p(-t), -d(-t), -q(-t), -B(-t))$ for $t = -\rho \ge 3$, which satisfy the exact same outer-tail ODE system with affine control $s(b) = \frac{36}{25} + \frac{14}{5} b$ because~\eqref{eq:S-inner} maps under $B \mapsto -B$ to~\eqref{eq:S-outer} while flipping the signs of $p, d, q, B$ leaves $J$ invariant and negates $a_0$.

\begin{proposition}[Unified tail invariant tube]\label{prop:tail-tube}
Let $t_0 \in \R$, $r_{\min} \ge 2$, $Q_0 \in [1, 12]$, and $M_{\mathrm{cap}} > 0$ satisfy $(9/10)^2 + 1/200 \le 1 - M_{\mathrm{cap}}/r_{\min}$.
Let $(r_t, v_t, d_t, q_t, b_t) : \R \to \R^5$ be continuous and satisfy the outer-tail ODE with $s = \frac{36}{25} + \frac{14}{5} b_t$ at every $t \ge t_0$ where $r_t \ge 1$, $|v_t| \le 3$, $|d_t| \le 1$, $|q_t| \le 5$, $|b_t| \le 4$, and $b_t \le -11/5$.
Suppose that at $t = t_0$,
\begin{align*}
  r_t(t_0) &> r_{\min}, &
  \frac{9}{10} < v_t(t_0) &< \frac{21}{20}, &
  -\frac{59}{20} < b_t(t_0) &< -\frac{9}{4}, \\
  r_t(t_0)^4 |d_t(t_0)| &< \frac{1}{1000}, &
  r_t(t_0)^3 |q_t(t_0)| &< Q_0, &
  2 M(t_0) + \frac{10^{-4}}{r_t(t_0)} &< M_{\mathrm{cap}}.
\end{align*}
Then for all $t \ge t_0$,
\begin{align*}
  r_t(t) &\ge r_{\min}, &
  \frac{9}{10} \le v_t(t) &\le \frac{21}{20}, &
  -\frac{59}{20} \le b_t(t) &\le -\frac{9}{4}, \\
  r_t(t)^4 |d_t(t)| &\le \frac{1}{1000}, &
  r_t(t)^3 |q_t(t)| &\le Q_0, &
  2 M(t) &\le M_{\mathrm{cap}}.
\end{align*}
\end{proposition}

\begin{proof}[Proof outline]
For $b \in [-59/20, -9/4]$ and $s = \frac{36}{25} + \frac{14}{5} b$, elementary polynomial inequalities show:
(i) $s^2/2 - 2b^2 \ge 8/5$, whence $J \le 50 d^2$;
(ii) the $b$-drift is strictly negative at $b = -9/4$ and strictly positive at $b = -59/20$ for all $v \in [9/10, 21/20]$;
(iii) $\frac{d}{dt}(r_t^4 d_t)^2 \le -\frac{1}{10 r_t}(r_t^4 d_t)^2 \le 0$;
(iv) on the face $r_t^3 |q_t| = Q_0$, the leading coefficient satisfies $\frac{1}{2}(4b^2 - s^2 + 3) v_t \le -\frac{9}{100}$ while the $d_t$-dependent perturbation is bounded in magnitude by $\frac{3}{100} Q_0$, giving $\frac{d}{dt}(r_t^3 q_t)^2 \le \frac{2}{r_t}\bigl(-\frac{9}{100} Q_0^2 + \frac{3}{100} Q_0\bigr) < 0$ since $Q_0 \ge 1$;
(v) $\frac{d}{dt}(2M + 10^{-4}/r_t) = \frac{v_t}{r_t^2}\bigl(\frac{2b^2+s^2}{9} r_t^4 d_t^2 - 10^{-4}\bigr) < 0$ since $(r_t^4 d_t)^2 \le 10^{-6}$ and $r_t \ge 2$;
and (vi) the upper bound $2M \le M_{\mathrm{cap}}$ with $r_t \ge r_{\min}$ keeps $v_t^2 = 1 - 2M/r_t + \frac{r_t^2}{4}(q_t + d_t/3)^2 \ge 1 - M_{\mathrm{cap}}/r_{\min} > (9/10)^2$, while $J \le 50 d_t^2$ keeps $v_t < 21/20$.
A first-exit argument from the open tube rules out escape across every boundary face.
\end{proof}

Applying Proposition~\ref{prop:tail-tube} at $\rho = 7/2$ with $(r_{\min}, Q_0, M_{\mathrm{cap}}) = (9/2, 11, 38551/100000)$ and to the reflected inner tail at $t = -\rho = 3$ with $(r_{\min}, Q_0, M_{\mathrm{cap}}) = (23/10, 1, 2/5)$ yields global control of $Y(\rho)$ on all of $\R$ once the compact core $[-3, 7/2]$ satisfies the core inequalities of Section~\ref{sec:certificate}.

\begin{proposition}[Global vacuum data, completeness, two-ended AF decay, and ADM mass]\label{prop:global-af}
Assume the trajectory $Y(\rho)$ satisfies $Y(\rho) \in \mathcal{B}_{\mathrm{core}}$ on $[-3, 7/2]$ together with the terminal entry bounds of Table~\ref{tab:core-queries} at $\rho = -3$ and $\rho = 7/2$.
Then:
\begin{enumerate}[label=(\arabic*), leftmargin=2.2em]
  \item $Y(\rho)$ solves the unclamped vacuum ODE system~\eqref{eq:five-state-ode} for all $\rho \in \R$, with $r(\rho) > 0$ globally and $r(\rho) \ge 9/2 + \frac{9}{10}(\rho - 7/2)$ for $\rho \ge 7/2$ and $r(\rho) \ge 23/10 + \frac{9}{10}(-\rho - 3)$ for $\rho \le -3$;
  \item there exists an explicit isotropic scale $C > 0$ such that $r(\rho) - R(\rho) = O(1)$ and $r(\rho)/R(\rho) \to 1$ as $\rho \to +\infty$, and the resulting tensor fields $(g, k)$ in~\eqref{eq:g-ansatz}--\eqref{eq:k-ansatz} form a smooth, geodesically complete, two-ended asymptotically flat Einstein vacuum initial data set on $\R^3 \setminus \{0\}$ (with standard $\tau = 1$ decay at $\|x\| \to \infty$ and, after a Kelvin inversion $\Phi_{c_{\mathrm{in}}}$, at $\|x\| \to 0$);
  \item at the exterior end $\|x\| \to \infty$, the ADM momentum vanishes ($P_{\mathrm{ADM}} = 0$) and the ADM energy and mass equal $m_{\mathrm{ADM}} := \sup_{\rho \ge 7/2} M(\rho) = \lim_{\rho \to +\infty} M(\rho)$, satisfying
  \begin{equation}\label{eq:adm-bound}
    0 < m_{\mathrm{ADM}} \qquad\text{and}\qquad 2 m_{\mathrm{ADM}} < \frac{38551}{100000}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
Part~(1) combines the core box enclosure on $[-3, 7/2]$ with Proposition~\ref{prop:tail-tube} on both tails, verifying that the clamped field agrees with $F$ everywhere on $\R$.
Since $\int_0^{\pm\infty} r(\rho)^{-1}\,d\rho$ diverges logarithmically (as $r(\rho) \sim |\rho|$), $R(\rho)$ is a diffeomorphism $\R \to (0, \infty)$; completeness of $(\R^3 \setminus \{0\}, d_g)$ follows from the radial lower bound on path length since $\rho \to \pm\infty$ at the two ends.
On the outer tail, $M(\rho)$ is nondecreasing (by~\eqref{eq:modified-mass-deriv} since $p \ge 9/10 > 0$), while $2M(\rho) + 10^{-4}/r(\rho)$ is nonincreasing and bounded above by $38551/100000$ at $\rho = 7/2$; hence $m_{\mathrm{ADM}} = \lim_{\rho \to \infty} M(\rho)$ exists and satisfies $2m_{\mathrm{ADM}} < 38551/100000$.
Positivity $m_{\mathrm{ADM}} > 0$ follows because $p(7/2) < 1$ implies $M(7/2) > 0$.
The decay bounds $r^4 |d| \le 10^{-3}$ and $r^3 |q| \le 11$ yield $r(\rho) - R(\rho) = O(1)$, $r(\rho)(1 - p(\rho)) \to m_{\mathrm{ADM}}$, and the standard $\tau = 1$ asymptotic estimates $g_{ij} - \delta_{ij} = O(R^{-1})$, $\partial_a g_{ij} = O(R^{-2})$, $\partial_a \partial_b g_{ij} = O(R^{-3})$, $k_{ij} = O(R^{-2})$, and $\partial_a k_{ij} = O(R^{-3})$ (in fact $k$ decays at order $R^{-3}$).
Integrating the ADM energy and momentum fluxes over Euclidean spheres $\|x\| = R$ gives $E_{\mathrm{ADM}} = m_{\mathrm{ADM}}$ and $P_{\mathrm{ADM}} = 0$.
The inner end satisfies the same decay bounds after Kelvin inversion $y = (c_{\mathrm{in}}^2/\|x\|^2)x$ with $c_{\mathrm{in}} > 0$ chosen so that $r(\rho) R(\rho) \to c_{\mathrm{in}}^2$ as $\rho \to -\infty$.
(In Lean~4, the intermediate core hypothesis structure \code{AxisymmetricCoreBounds} bundles the core-box and terminal entry inequalities together with the round-sphere barrier and horizon-band radius bounds used in Sections~\ref{sec:outermost} and~\ref{sec:area}, all discharged together by the interval certificate of Section~\ref{sec:certificate}.)
\end{proof}

\section{Existence and Smoothness of the Axisymmetric MOTS Through Both Poles}\label{sec:mots}

Consider an axisymmetric surface defined in proper-distance and polar-cosine coordinates $(\rho, u)$ by $\rho = f(u)$, i.e.\ the zero level set of $F_f(x) := \rho(\|x\|) - f(x_3/\|x\|)$ on $\R^3 \setminus \{0\}$.
Write $v = f'(u)$, $z := (1 - u^2) v^2 / r(\rho)^2$, and define the Legendre-type spherical operator
\[
  L f(u) := \bigl((1 - u^2) f'(u)\bigr)' = (1 - u^2) f''(u) - 2 u f'(u).
\]
Evaluating $a = a_0 + a_2 d u^2$ and $c = \frac{1}{2}(q + S d + (d - S d)u^2)$ at $\rho$, set
\begin{align}
  T(\rho, u, v) &:= q + d u^2 + \frac{z(a - c) - 2(1 - u^2) u v B d / r}{1 + z}, \label{eq:graph-trace}\\
  G(\rho, u, v) &:= (2 + 3z) p r + u v z + r^2 (1 + z)^{3/2} T(\rho, u, v). \label{eq:graph-rhs}
\end{align}

\begin{lemma}[Exact scalar graph equation through the poles]\label{lem:graph-eq}
Let $(g, k)$ be an axisymmetric ansatz~\eqref{eq:g-ansatz}--\eqref{eq:k-ansatz} with admissible radial profile $r$, let $f$ be $C^2$ near $u = x_3/\|x\| \in [-1, 1]$ at $x \in \R^3 \setminus \{0\}$, and set $\rho = \rho(\|x\|)$ and $v = f'(u)$.
Then $\tr_{S, g} k(x) = T(\rho, u, v)$ and
\[
  r(\rho)^2 (1 + z)^{3/2}\, \theta_+(x) = G(\rho, u, v) - L f(u),
\]
including at the poles $u = \pm 1$.
In particular, $\theta_+(x) = 0 \iff L f(u) = G(\rho, u, v)$ and $\theta_+(x) > 0 \iff L f(u) < G(\rho, u, v)$.
\end{lemma}

Because $L f = ((1 - u^2) f')'$ degenerates at $u = \pm 1$, we invert $L$ on the extended interval $[0, 9/8]$ using a pole-regular integral operator.
Introduce the explicit degree-$6$ even polynomial seed
\begin{equation}\label{eq:seed-poly}
  f_0(u) := 10^{-9}\bigl(-408252279 - 1342443 u^2 + 20443 u^4 - 369 u^6\bigr).
\end{equation}
For $h \in C([0, 9/8])$, let $\bar h := \int_0^1 h(t)\,dt$ and define
\[
  (Q h)(u) := \frac{\bar h - \int_0^1 h(1 + (u - 1)t)\,dt}{1 + u}, \qquad
  (B h)(u) := \int_{9/16}^u (Q h)(t)\,dt \qquad (u \in [0, 9/8]).
\]
Extend $Q h$ oddly and $B h$ evenly to $\R$ (via the constant extension of $h$ outside $[0, 9/8]$).
Direct integral estimation yields the uniform operator bounds
\begin{equation}\label{eq:QB-bounds}
  \|Q h - Q \tilde h\|_{C([-9/8, 9/8])} \le \|h - \tilde h\|_\infty, \qquad
  \|B h - B \tilde h\|_{C([0, 9/8])} \le \frac{9}{16} \|h - \tilde h\|_\infty,
\end{equation}
and the flux identity
\begin{equation}\label{eq:flux-id}
  (1 - u^2) (Q h)(u) = \int_0^u \bigl(h(|t|) - \bar h\bigr)\,dt \qquad \text{for all } u \in (-9/8, 9/8).
\end{equation}
Set $f_h := f_0 - \bar h + B h$ and $v_h := f_0' + Q h = f_h'$, and define the shifted update operator $\mathcal{T}$ on the closed ball $\overline{B} := \{h \in C([0, 9/8]) : \|h\|_\infty \le 1/40000\}$ by
\begin{equation}\label{eq:update-map}
  (\mathcal{T} h)(u) := G\bigl(f_h(u), u, v_h(u)\bigr) - L f_0(u) + \bar h.
\end{equation}
Observe that if $\mathcal{T} h = h$ on $[0, 9/8]$, then $L f_0(u) + h(u) - \bar h = G(f_h(u), u, v_h(u))$, so~\eqref{eq:flux-id} implies $\bigl((1 - u^2) v_h\bigr)'(u) = G(f_h(u), u, v_h(u))$ on $(-9/8, 9/8)$ by evenness of $f_h$ and oddness of $v_h$.

\begin{proposition}[Banach contraction and shell confinement]\label{prop:contraction}
Suppose that on the graph band $\rho \in [-0.411, -0.407]$, $u \in [0, 9/8]$, and $|v| \le 1/250$, the function $G$ satisfies the derivative bounds
\[
  |\partial_\rho G(\rho, u, v) - 1| \le \frac{3}{20}, \qquad
  |\partial_v G(\rho, u, v)| \le \frac{17}{100},
\]
and the polynomial seed satisfies $|G(f_0(u), u, f_0'(u)) - L f_0(u)| \le 1/1500000$ for all $u \in [0, 9/8]$.
Then $\mathcal{T}$ maps $\overline{B}$ into $\overline{B}$ as a strict contraction with constant $97/100$.
It admits a fixed point $h^* \in \overline{B}$ (unique by Banach's contraction principle), yielding a $C^1$ even profile $f := f_{h^*}$ with $v := f'$ satisfying $f(u) \in [-0.40962, -0.4082]$ and $|f'(u)| \le 1/250$ for all $u \in [-1, 1]$.
\end{proposition}

\begin{proof}
For $h, \tilde h \in \overline{B}$ and $u \in [0, 9/8]$,~\eqref{eq:QB-bounds} gives $|f_h(u) - f_{\tilde h}(u)| \le (1 + 9/16)\|h - \tilde h\|_\infty = \frac{25}{16}\|h - \tilde h\|_\infty$ and $|v_h(u) - v_{\tilde h}(u)| \le \|h - \tilde h\|_\infty$.
Since $f_0(u) \in [-0.4102, -0.4078]$ and $|f_0'(u)| \le 0.0035$ on $[0, 9/8]$, any $h \in \overline{B}$ stays inside $f_h(u) \in [-0.411, -0.407]$ and $|v_h(u)| \le 1/250$.
Writing $\mathcal{T} h - \mathcal{T}\tilde h = \bigl[(G(f_h, u, v_h) - f_h) - (G(f_{\tilde h}, u, v_{\tilde h}) - f_{\tilde h})\bigr] + (B h - B \tilde h)$ and applying the mean value theorem to $\rho \mapsto G(\rho, u, v) - \rho$ and $v \mapsto G(\rho, u, v)$ yields
\[
  \|\mathcal{T} h - \mathcal{T} \tilde h\|_\infty
  \le \left(\frac{3}{20}\cdot\frac{25}{16} + \frac{17}{100} + \frac{9}{16}\right) \|h - \tilde h\|_\infty
  = \frac{1547}{1600} \|h - \tilde h\|_\infty \le \frac{97}{100} \|h - \tilde h\|_\infty.
\]
Since $\|\mathcal{T} 0\|_\infty \le 1/1500000$, we have $\|\mathcal{T} h\|_\infty \le \frac{97}{100}\cdot\frac{1}{40000} + \frac{1}{1500000} = \frac{299}{12000000} < \frac{1}{40000}$, so $\mathcal{T}(\overline{B}) \subseteq \overline{B}$.
Banach's fixed-point theorem yields a unique $h^* \in \overline{B}$.
On $[-1, 1]$, elementary polynomial estimates give $-0.409575 \le f_0(u) \le -0.408252$, and the displacement is at most $\frac{25}{16 \cdot 40000} = 0.0000390625$, so $-0.40962 \le f(u) \le -0.4082$.
\end{proof}

\begin{proposition}[Pole regularity bootstrap and smooth MOTS]\label{prop:pole-reg}
Let $f = f_{h^*}$ and $v = f'$ be the fixed-point profile of Proposition~\ref{prop:contraction}.
Then $f \in C^\infty((-9/8, 9/8))$, and $L f(u) = G(f(u), u, f'(u))$ holds for all $u \in [-1, 1]$.
Consequently, $S_H := \{x \in \R^3 \setminus \{0\} : \rho(\|x\|) = f(x_3/\|x\|)\}$ is a compact regular zero level surface with globally smooth defining function $F_H(x) = \rho(\|x\|) - f(x_3/\|x\|)$ and is a future MOTS (as an immediate geometric corollary of the smooth radial graph representation, the mutually inverse smooth maps $w \mapsto R(f(w_3))w$ and $x \mapsto x/\|x\|$ exhibit $S_H$ as a smooth embedded $2$-sphere); if in addition $T(\rho, u, v) > 0$ on the collar $[-0.411, -0.4] \times [-9/8, 9/8] \times [-1/250, 1/250]$, then $\tr_{S_H} k > 0$ everywhere on $S_H$.
\end{proposition}

\begin{proof}
We prove $v \in C^n((-9/8, 9/8))$ by induction on $n \ge 0$.
The base case $n = 0$ holds by construction of $Q h^*$.
Suppose $v \in C^n((-9/8, 9/8))$, so $f \in C^{n+1}((-9/8, 9/8))$ and the forcing $g_0(u) := G(f(u), u, v(u))$ satisfies $((1 - u^2) v)' = g_0$ on $(-9/8, 9/8)$ with $g_0 \in C^n((-9/8, 9/8))$.
Consider the weighted powers $w_k(u) := (1 - u^2) v(u)^k$.
At every $u \in (-9/8, 9/8)$, an elementary difference-quotient identity gives
\[
  w_{k+1}'(u) = w_k'(u) v(u) + v(u)^k\bigl(g_0(u) + 2 u v(u)\bigr)
\]
without requiring differentiability of $v$ at $u$; by induction on $k$, every $w_k$ belongs to $C^{n+1}((-9/8, 9/8))$.
In~\eqref{eq:graph-trace}--\eqref{eq:graph-rhs}, every occurrence of $v$ enters solely through $w_1 = (1-u^2)v$, $w_2 = (1-u^2)v^2$, and $w_3 = (1-u^2)v^3$ (with $1 + z > 0$ throughout the band).
Hence $g_0$ automatically improves to $C^{n+1}((-9/8, 9/8))$.
Finally, near either pole $c_0 \in \{-1, 1\}$, integrating $((1-t^2)v)' = g_0$ from $c_0$ to $u$ yields the pole-average identity
\[
  (u + c_0) v(u) = -\int_0^1 g_0\bigl(c_0 + (u - c_0) t\bigr)\,dt,
\]
which holds also at $u = c_0$ by continuity since $g_0(c_0) = -2 c_0 v(c_0)$.
Because $u + c_0 \ne 0$ near $c_0$ and parametric differentiation under the integral preserves $C^{n+1}$ regularity, $v \in C^{n+1}((-9/8, 9/8))$.
By induction $f \in C^\infty((-9/8, 9/8))$, so $F_H(x) = \rho(\|x\|) - f(x_3/\|x\|)$ is $C^\infty$ on $\R^3 \setminus \{0\}$ with nonvanishing gradient, and Lemma~\ref{lem:graph-eq} yields $\theta_+ = 0$ and $\tr_{S_H} k > 0$ on $S_H$.
\end{proof}

\section{Global Outermostness Across All Three Trapped-Region Conventions}\label{sec:outermost}

We now show that $S_H$ encloses every weak outer domain $D \subseteq \R^3 \setminus \{0\}$---with no symmetry, connectedness, convexity, or graphicality assumption on $D$.

\begin{proposition}[Second-order contact maximum principle for conformal barriers]\label{prop:max-principle}
Let $g = \Psi(\|x\|) I$ be a smooth radial conformal metric on $M = \R^3 \setminus \{0\}$ with $\Psi > 0$, let $k$ be a smooth symmetric $2$-tensor on $M$, and let $D \subseteq M$ be a weak outer domain (Definition~\ref{def:three-regions}(c)).
Suppose $\phi : M \to \R$ is $C^2$, satisfies $\phi \le 0$ on $\{0 < \|x\| \le r_0\}$ for some $r_0 > 0$, and at every $x \in D$ with $\phi(x) > 0$ satisfies $\nabla \phi(x) \ne 0$ and $\theta_+[\phi](x) > 0$.
Then $\phi(x) \le 0$ for all $x \in D$.
\end{proposition}

\begin{proof}[Proof outline]
Suppose for contradiction that $\sup_D \phi > 0$.
Since $D$ is bounded away from $\infty$ ($\|x\| < R$) and $\phi \le 0$ on $\{0 < \|x\| \le r_0\}$, the set $K := D \cap \{r_0 \le \|x\| \le R\}$ is compact and nonempty, so $\phi$ attains a strictly positive maximum $c > 0$ at some $x_* \in D$.
The point $x_*$ cannot lie in the interior of $D$ (else $\nabla \phi(x_*) = 0$), so by Definition~\ref{def:three-regions}(c) there is a local $C^2$ support function $F$ near $x_*$ with $\nabla F(x_*) \ne 0$, $\theta_+[F](x_*) \le 0$, and $\{F \le F(x_*)\} \subseteq D$ near $x_*$.
Thus $\phi - c$ attains a local maximum of $0$ on the level set $\{F = F(x_*)\}$ at $x_*$, with outward normals aligned: $\nabla \phi(x_*) = \lambda \nabla F(x_*)$ for some $\lambda > 0$, and the tangential Hessians satisfy $D^2_T \phi(x_*) \le \lambda D^2_T F(x_*)$.
Because the Christoffel and extrinsic-curvature terms in $\theta_+$ depend only on the unit normal $N_g$, we obtain $\theta_+[\phi](x_*) \le \theta_+[F](x_*) \le 0$, contradicting $\theta_+[\phi](x_*) > 0$.
\end{proof}

\begin{theorem}[Global outermostness and equality of the three trapped-region frontiers]\label{thm:outermost}
Suppose in addition to Propositions~\ref{prop:global-af} and~\ref{prop:pole-reg} that:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item on $[-2/5, 7/2]$, the trajectory satisfies $2p/r + q + \min(0, d) \ge 1/50$; and
  \item on the collar $[-0.411, -2/5] \times [-9/8, 9/8] \times [-1/250, 1/250]$, we have $T(\rho, u, v) > 0$ and $\partial_\rho G(\rho, u, v) > 0$.
\end{enumerate}
Then:
\begin{enumerate}[label=(\arabic*), leftmargin=2.2em]
  \item every weak outer domain $D$ satisfies $D \subseteq \overline{D}^-(S_H)$;
  \item both $S_H$ and its exterior $D^+(S_H)$ are path-connected;
  \item $S_H$ is the outermost future MOTS in the sense of Definition~\ref{def:three-regions}(a), $\overline{D}^-(S_H)$ is a selected-end region, and
  \[
    T^+_{\mathrm{glob}}(g, k) = D^-(S_H), \qquad
    T^+_{\mathrm{sel}}(g, k) = T^+_{\mathrm{loc}}(g, k) = \overline{D}^-(S_H),
  \]
  so all three trapped regions share the exact same relative frontier $S_H$ in $\R^3 \setminus \{0\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
We apply Proposition~\ref{prop:max-principle} in two stages.
First, take the round-sphere barrier $\phi_1(x) := \|x\|^2 - R(-2/5)^2$.
On any round sphere $\rho \ge -2/5$, the future outer expansion satisfies $\theta_+ = 2p/r + q + d u^2 \ge 2p/r + q + \min(0, d)$.
This quantity is at least $1/50 > 0$ on $[-2/5, 7/2]$ by~(i), and on $[7/2, \infty)$ the outer tail bounds of Proposition~\ref{prop:tail-tube} ($r \ge 9/2$, $p \ge 9/10$, $r^3 |q| \le 11$, $r^4 |d| \le 10^{-3}$) give $2p/r + q + \min(0, d) > 0$ as well.
Hence Proposition~\ref{prop:max-principle} confines every weak outer domain $D$ to $\{\rho(\|x\|) \le -2/5\}$.

Second, take the MOTS defining function $\phi_2(x) := F_H(x) = \rho(\|x\|) - f(x_3/\|x\|)$.
At any $x \in D$ with $\phi_2(x) > 0$, Stage~1 gives $f(u) < \rho(\|x\|) \le -2/5$, so both $f(u)$ and $\rho(\|x\|)$ lie in the collar $[-0.411, -2/5]$.
Since $\partial_\rho G > 0$ on the collar by~(ii), strict monotonicity in $\rho$ yields
\[
  L f(u) = G\bigl(f(u), u, f'(u)\bigr) < G\bigl(\rho(\|x\|), u, f'(u)\bigr),
\]
so Lemma~\ref{lem:graph-eq} gives $\theta_+[\phi_2](x) > 0$.
Applying Proposition~\ref{prop:max-principle} yields $\phi_2 \le 0$ on $D$, proving~(1).

For~(2), the continuous radial parametrization $(s, w) \mapsto R(s + f(w_3)) w$ maps $J \times S^2$ onto $\{x \in \R^3 \setminus \{0\} : F_H(x) \in J\}$; taking $J = \{0\}$ and $J = (0, \infty)$ shows that $S_H$ and $D^+(S_H)$ are path-connected.
Hence $\overline{D}^-(S_H)$ is a selected-end region (and a weak outer domain).
Since every weak outer domain is contained in $\overline{D}^-(S_H)$, we obtain $T^+_{\mathrm{sel}} = T^+_{\mathrm{loc}} = \overline{D}^-(S_H)$, $T^+_{\mathrm{glob}} = D^-(S_H)$, and $M \cap \partial \overline{D}^-(S_H) = M \cap \partial D^-(S_H) = S_H$, proving~(3).
\end{proof}

\section{Horizon Area Lower Bound and Five-Percent Surplus}\label{sec:area}

To avoid any numerical surface quadrature, we bound $|S_H|_g$ from below by radial projection onto a Euclidean sphere combined with the uniform radius lower bound on the narrow MOTS shell.

\begin{proposition}[Radial-projection area lower bound]\label{prop:area-proj}
Let $r$ be an admissible radial profile and let $S = \{x \in \R^3 \setminus \{0\} : \rho(\|x\|) = f(x_3/\|x\|)\}$ be an axisymmetric bounding surface whose profile $f$ is $C^2$ on $(-9/8, 9/8)$ and satisfies $a \le f(u) \le b$ for all $u \in [-1, 1]$, and suppose $r(\rho) \ge r_* > 0$ for all $\rho \in [a, b]$.
Then the intrinsic Riemannian area of $S$ in the metric $g = (r(\rho)/\|x\|)^2 I$ satisfies
\begin{equation}\label{eq:area-proj}
  |S|_g \ge 4\pi r_*^2 \exp\!\left(-2 \int_a^b \frac{d\rho}{r(\rho)}\right).
\end{equation}
\end{proposition}

\begin{proof}[Proof outline]
For every $x \in S$, the Riemannian area Jacobian of $g = (r(\rho)/\|x\|)^2 I$ satisfies
\[
  \frac{\sqrt{\det g(x)}\, |dF(x)|_g}{|\nabla F(x)|_e} = \left(\frac{r(\rho(\|x\|))}{\|x\|}\right)^2 \ge \frac{r_*^2}{R(b)^2},
\]
since $\|x\| = R(f(u)) \le R(b)$.
Moreover, radial projection $\pi_{R(a)}(x) := R(a) x / \|x\|$ maps $S$ onto the Euclidean sphere $\partial B(0, R(a))$ and is $1$-Lipschitz on $\{\|x\| \ge R(a)\}$, so $\mathcal{H}^2_e(S) \ge \mathcal{H}^2_e(\partial B(0, R(a))) = 4\pi R(a)^2$.
Multiplying these two inequalities and using $R(a)/R(b) = \exp\bigl(-\int_a^b r(\rho)^{-1}\,d\rho\bigr)$ yields~\eqref{eq:area-proj}.
\end{proof}

\begin{theorem}[Five-percent area surplus]\label{thm:area-surplus}
Assume that $r(\rho) \ge r_* := 39655/100000$ for all $\rho \in [a, b] := [-40962/100000, -4082/10000]$, together with $0 < 2m_{\mathrm{ADM}} < 38551/100000$ from Proposition~\ref{prop:global-af}.
Then the smooth outermost future MOTS $S_H$ of Theorem~\ref{thm:outermost} satisfies
\[
  |S_H|_g > \frac{21}{20}\, 16\pi m_{\mathrm{ADM}}^2.
\]
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:contraction}, $f(u) \in [a, b]$ for all $u \in [-1, 1]$, where $b - a = 142/100000$.
Since $r(\rho) \ge r_*$ on $[a, b]$ and $e^{-t} \ge 1 - t$ for all $t \in \R$,
\[
  \exp\!\left(-2 \int_a^b \frac{d\rho}{r(\rho)}\right)
  \ge \exp\!\left(-\frac{2(b - a)}{r_*}\right)
  \ge 1 - \frac{284}{39655} = \frac{39371}{39655}.
\]
Proposition~\ref{prop:area-proj} therefore gives
\[
  \frac{|S_H|_g}{4\pi}
  \ge r_*^2 \cdot \frac{39371}{39655}
  = \frac{39655 \cdot 39371}{10^{10}}
  = \frac{1561257005}{10^{10}}.
\]
On the other hand,~\eqref{eq:adm-bound} implies
\[
  \frac{21}{20}(2 m_{\mathrm{ADM}})^2
  < \frac{21}{20}\left(\frac{38551}{100000}\right)^2
  = \frac{156048858105}{10^{12}}
  < \frac{1561257005}{10^{10}}
  \le \frac{|S_H|_g}{4\pi}.
\]
Multiplying by $4\pi$ yields $|S_H|_g > \frac{21}{20}\cdot 16\pi m_{\mathrm{ADM}}^2$.
\end{proof}

\section{A Posteriori Polynomial-Tube Certificate and Numerical Obligations}\label{sec:certificate}

The preceding sections reduce the headline counterexample (Theorem~\ref{thm:main} and Corollary~\ref{cor:refutation}) inside Lean~4 to a finite set of compact-domain inequalities on $[-3, 7/2]$ and on the graph collar $[-0.411, -2/5]$.
To isolate the numerical calculation cleanly from all PDE and geometric reasoning, we formulate an a posteriori polynomial-tube interface whose hypotheses refer solely to explicit polynomials and explicit vector-field evaluations, never to the unknown ODE solution $Y(\rho)$.

\subsection{Affine-Face Polynomial Tubes}\label{sec:tubes}

For a signed step from $a$ to $b$ in $\R$, write $t(s) := a + (b - a)s$ for $s \in [0, 1]$ and $h := b - a$.
A \emph{segment} $T = (P, A, B, W, R, D, L)$ on $[a, b]$ consists of five polynomials $P_0, \dots, P_4 \in \R[s]$, initial and terminal error radii $A, B \in \R^5$, box widths $W \in \R^5$, defect bounds $R \in \R^5$, signed diagonal Jacobian upper bounds $D \in \R^5$, and off-diagonal Jacobian magnitude bounds $L_{ij} \ge 0$ ($i \ne j$).
Define the affine error radius $\mathrm{rad}_i(s) := A_i + (B_i - A_i)s$, the scaled field $H_i(s, y) := h F_i(t(s), y)$, and the off-diagonal budget $U_i := R_i + \sum_{j \ne i} L_{ij} W_j$.

Given a pointwise query predicate $Q(\rho, y)$, the segment $T$ is \emph{$Q$-valid} if for all $i \in \{0, \dots, 4\}$:
\begin{enumerate}[label=(V\arabic*), leftmargin=2.4em]
  \item $A_i \le W_i$ and $B_i \le W_i$;
  \item $|H_i(s, P(s)) - P_i'(s)| \le R_i$ for all $s \in [0, 1]$;
  \item for all $s \in [0, 1]$ and all $y$ with $|y_j - P_j(s)| \le W_j$, the map $y \mapsto H_i(s, y)$ is differentiable with $\partial_{y_i} H_i(s, y) \le D_i$ and $|\partial_{y_j} H_i(s, y)| \le L_{ij}$ ($j \ne i$);
  \item both strict affine-face inequalities hold:
  \[
    D_i A_i + U_i < B_i - A_i, \qquad D_i B_i + U_i < B_i - A_i;
  \]
  \item for all $s \in [0, 1]$ and every $y$ satisfying $|y_j - P_j(s)| \le \mathrm{rad}_j(s)$, we have $y \in \mathcal{B}_{\mathrm{core}}$ and $Q(t(s), y)$.
\end{enumerate}

\begin{proposition}[First-contact propagation of polynomial-tube chains]\label{prop:tube-sound}
If $T$ is $Q$-valid on $[a, b]$ and $|Y_i(a) - P_i(0)| < A_i$ for all $i$, then $|Y_i(t(s)) - P_i(s)| < \mathrm{rad}_i(s)$ for all $s \in [0, 1]$ and all $i$; in particular, $Y(b)$ lies in the closed terminal box $P(1) + [-B, B]$, and $Y(\rho) \in \mathcal{B}_{\mathrm{core}}$ with $Q(\rho, Y(\rho))$ holds for every $\rho$ between $a$ and $b$.
Consequently, if two finite chains of $Q$-valid segments start at $Y(0)$ with $|Y_i(0) - P_i^{(1)}(0)| < A_i^{(1)}$, link each closed terminal box strictly inside the next segment's open initial box, and reach $\rho = -3$ and $\rho = 7/2$ respectively, then $Y(\rho) \in \mathcal{B}_{\mathrm{core}}$ and $Q(\rho, Y(\rho))$ hold for every $\rho \in [-3, 7/2]$.
\end{proposition}

\begin{proof}
Define the ten face functions $E_{i,\sigma}(s) := \sigma(Y_i(t(s)) - P_i(s)) - \mathrm{rad}_i(s)$ for $i \in \{0, \dots, 4\}$ and $\sigma \in \{-1, +1\}$.
At $s = 0$, every $E_{i,\sigma}(0) < 0$.
At any hypothetical first contact $s_* \in (0, 1]$ where all $E_{j,\tau}(s_*) \le 0$ and some $E_{i,\sigma}(s_*) = 0$, the state $y = Y(t(s_*))$ lies in $P(s_*) + [-\mathrm{rad}(s_*), \mathrm{rad}(s_*)] \subseteq \mathcal{B}_{\mathrm{core}}$ by~(V5) and also satisfies the a priori trajectory bound $r(t(s_*)) \le r_{\mathrm{env}}(t(s_*))$, so $\chi(t(s_*), y) = 1$ and the clamped ODE agrees with the unclamped field $F$ at $t(s_*)$.
Applying the mean value theorem along the segment from $P(s_*)$ to $y$ together with~(V2)--(V3) (retaining the sign of $D_i$ on the active coordinate where $\sigma(y_i - P_i(s_*)) = \mathrm{rad}_i(s_*) \ge 0$) gives
\[
  E_{i,\sigma}'(s_*) \le D_i\,\mathrm{rad}_i(s_*) + U_i - (B_i - A_i) < 0
\]
by convex interpolation of~(V4).
A strictly negative derivative at a first zero from below is impossible, so $E_{i,\sigma}(s) < 0$ for all $s \in [0, 1]$.
Induction over both chains establishes the conclusion on $[-3, 7/2]$.
\end{proof}

\subsection{Core and Graph Queries}\label{sec:queries}

The single query predicate $Q(\rho, y)$ required by Proposition~\ref{prop:tube-sound} combines two families of algebraic inequalities on free box variables $y = (r, p, d, q, B)$:
\begin{enumerate}[label=(\alph*), leftmargin=2.2em]
  \item \emph{Core queries.} At $\rho = -3$ and $\rho = 7/2$, the terminal boxes must satisfy the tail-entry inequalities summarized in Table~\ref{tab:core-queries}; on $[-2/5, 7/2]$, every box point must satisfy $2p/r + q + \min(0, d) \ge 1/50$; and on $[-0.40962, -0.4082]$, every box point must satisfy $r \ge 39655/100000$.
  \item \emph{Graph queries on the collar $\rho \in [-0.411, -2/5]$.} Every box point must satisfy $B > 39/20$, so that $S(\rho, B) = \frac{36}{25} - \frac{14}{5} B$ holds in a neighborhood of $(\rho, Y(\rho))$ by~\eqref{eq:S-inner}.
  Writing $T_{\mathrm{loc}}(y, u, v)$ and $G_{\mathrm{loc}}(y, u, v)$ for~\eqref{eq:graph-trace}--\eqref{eq:graph-rhs} with this affine substitution, every box point must satisfy:
  \begin{itemize}[leftmargin=1.6em]
    \item for all $u \in [-9/8, 9/8]$ and $|v| \le 1/250$: $T_{\mathrm{loc}}(y, u, v) > 0$ and $D_y G_{\mathrm{loc}}(y, u, v)[F(\rho, y)] > 0$, and on the narrower band $\rho \in [-0.411, -0.407]$ also $|D_y G_{\mathrm{loc}}(y, u, v)[F(\rho, y)] - 1| \le 3/20$;
    \item for $\rho \in [-0.411, -0.407]$, $u \in [0, 9/8]$, and $|v| \le 1/250$: $|\partial_v G_{\mathrm{loc}}(y, u, v)| \le 17/100$;
    \item for every $u \in [0, 9/8]$ with $f_0(u) = \rho$: $|G_{\mathrm{loc}}(y, u, f_0'(u)) - L f_0(u)| \le 1/1500000$.
  \end{itemize}
\end{enumerate}

\begin{table}[ht]
\centering
\caption{Terminal tail-entry inequalities checked on the entire terminal boxes at $\rho = -3$ ($\sigma = -1$) and $\rho = 7/2$ ($\sigma = +1$). Both ends also require $0.9 < \sigma p < 1$, $-2.95 < \sigma B < -2.25$, and $|r^4 d| < 0.001$.}
\label{tab:core-queries}
\small
\begin{tabular}{rrrr}
\toprule
Endpoint $\rho$ & Lower bound for $r$ & Upper bound for $|r^3 q|$ & Upper bound for $2M + 10^{-4}/r$ \\
\midrule
$-3$ & $2.3$ & $1$ & $0.4$ \\
$7/2$ & $4.5$ & $11$ & $0.38551$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Interval-Jet Implementation in the Ancillary Verifier}\label{sec:verifier-method}

The ancillary verifier \code{anc/verify.py} (paired with the pure-Python standard-library interval engine \code{anc/dyadic.py}) constructs degree-$9$ exact-dyadic center polynomials $P_i(s)$ on adaptive subdivisions of $[0, -3]$ and $[0, 7/2]$ (all endpoints exact multiples of $10^{-6}$) and verifies~(V1)--(V5) rigorously without any floating-point inputs, precomputed trajectories, or unvalidated samples:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Defect via order-$9$ Taylor jets and frozen transition collars.} Evaluating the composed field $H(s) = h F(a + hs, P(s))$ as an order-$9$ Taylor jet at $s = 0$ and over the full shifted polynomial range $P([0, 1])$ bounds $|H_i(s, P(s)) - P_i'(s)|$ by
  \[
    R_i := \sum_{j=0}^{8} |H_{i,j}(0) - (j+1) c_{i,j+1}| + \sup_{s \in [0, 1]} |H_{i,9}(s)|.
  \]
  When a smooth transition argument $t$ lies in the collar $0 < t \le 1/50$ (or symmetrically $1 - t \le 1/50$), elementary inequalities give $0 \le \tau(t) \le e^{-48} < 10^{-20}$ and $0 \le \tau'(t) \le 2504 e^{-48} < 10^{-16}$.
  For the pointwise defect at any fixed $s_* \in [0, 1]$, freezing each collar cutoff at its actual constant value $\tau(t(s_*)) \in [0, 10^{-20}]$ (or $[1 - 10^{-20}, 1]$) allows Taylor's theorem to apply with constant parameters across $[0, 1]$, avoiding higher derivatives of $\tau$ near $0$ or $1$.
  In contrast, the state Jacobian $D_y H$ differentiates the actual field and incorporates the true slope bound $|\tau'| \le 10^{-16}$.
  \item \emph{Graph bounds and $1024$-cell seed residual.} Each collar segment intersecting $[-0.411, -0.4]$ is subdivided into $32$ time slices paired with $32$ intervals covering $[-9/8, 9/8]$ and the full slope interval $[-1/250, 1/250]$; first-order jets in $y$ (along $F(\rho, y)$) and in $v$ certify $T_{\mathrm{loc}} > 0$, $\partial_\rho G_{\mathrm{loc}}$, and $\partial_v G_{\mathrm{loc}}$.
  For the seed residual, $[0, 9/8]$ is partitioned into $1024$ dyadic cells $I$; for every intersecting segment and any constant displacement $e \in [-W, W]$, a first-order jet in $u$ encloses $D_e'(u)$ where $D_e(u) = G_{\mathrm{loc}}(P(s(f_0(u))) + e, u, f_0'(u)) - L f_0(u)$, and the mean value theorem from the midpoint $c$ of $I$ certifies $|D_e(u)| \le 1/1500000$ uniformly over $I$.
  \item \emph{Dual arithmetic engines.} The default mode uses Arb $160$-bit real balls via \code{python-flint}; the \code{-{}-dyadic} mode uses \code{anc/dyadic.py}, which depends solely on the Python standard library (\code{fractions}, \code{functools}, \code{math}) and represents intervals as outward-rounded integer multiples of $2^{-192}$ (computing $e^{-p}$ via range reduction to $[0, 1/8]$, degree-$40$ interval Horner evaluation with verified remainder bound $2^{192} \le 8^{41}\cdot 41!$, and repeated squaring).
\end{itemize}

\section{Formalization, Independent Certificate Verification, and Trust Boundary}\label{sec:formalization}

\subsection{Lean~4 Formalization and Axiom Audit}\label{sec:lean-audit}

The headline counterexample theorems in \code{Main.lean} (Theorem~\ref{thm:main} and Corollary~\ref{cor:refutation}) and their complete deduction from \code{VacuumIntervalCertificate} (via Theorems~\ref{thm:outermost} and~\ref{thm:area-surplus}) are formally verified in Lean~4 (\code{4.35.0}, commit \nolinkurl{eb6cafb7290e8bd5f2937522d8d804f58f02bafc}) across $24$ modules ($13{,}697$ lines of Lean code) in the public repository pinned at commit \nolinkurl{9ef329dfa7bb9b621df6747d41d3a1dd683ca198}~\cite{TruthMinesPenrose2026} (subdirectory \code{TruthMines/VacuumApparentHorizonPenrose}, Git tree SHA \nolinkurl{43401210f83a05a732976751ae3c52248bfe6db4}).
Where the exposition notes immediate geometric or analytic consequences not separately packaged into \code{Main.lean}---specifically, that the smooth radial graph parametrization $w \mapsto R(f(w_3))w$ from $S^2$ (used in \code{SelectedEnd.lean} to prove \code{IsPathConnected S\_H.carrier}) is a diffeomorphism with $S^2$, and that Banach's contraction principle gives uniqueness of the fixed point in Proposition~\ref{prop:contraction}---these are standard corollaries outside the formalized theorem statements; likewise, several intermediate Lean lemmas (e.g., in \code{AxisymmetricVacuumODE}, \code{GraphEquation}, \code{GraphFixedPoint}, \code{GraphSolution}, \code{OutermostMOTSFoliation}, \code{SelectedEnd}, and \code{HorizonArea}) are stated directly for our constructed solution under the bundled premise records \code{AxisymmetricCoreBounds} and \code{AxisymmetricGraphBounds} rather than under minimal standalone hypotheses.
Reproducing the compiled build and audit from the pinned commit:
\begin{quote}\footnotesize\ttfamily\raggedright
lake build TruthMines.VacuumApparentHorizonPenrose.Main\\
python3 tools/verify\_lean.py -{}-compiled -{}-require-compiled \textbackslash\\
\hspace*{2em}TruthMines/VacuumApparentHorizonPenrose/Main.lean
\end{quote}
succeeds with zero errors, zero \code{sorry}, zero \code{native\us decide}, and zero custom axioms.
Executing \texttt{\#print axioms} on all three headline theorems in \code{Main.lean}---namely \code{exists\us vacuum\us counterexample\us with\us local\us frontier}, \code{exists\us pure\us vacuum\us outermost\us mots\us violating\us penrose\us inequality}, and \code{pure\us vacuum\us apparent\us horizon\us penrose\us conjecture\us false}---reports exclusively the three standard Lean~4 axioms:
\begin{quote}\footnotesize\ttfamily\raggedright
[propext, Classical.choice, Quot.sound]
\end{quote}
Table~\ref{tab:decl-map} records the correspondence between the numbered results in this paper and the kernel-checked Lean~4 declarations.

\begin{table}[ht]
\centering
\caption{Correspondence between numbered results in this paper and Lean~4 declarations under namespace \code{TruthMines.VacuumApparentHorizonPenrose} at pinned commit \nolinkurl{9ef329dfa7bb9b621df6747d41d3a1dd683ca198}.}
\label{tab:decl-map}
\scriptsize
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.18\textwidth} >{\raggedright\arraybackslash}p{0.26\textwidth} >{\raggedright\arraybackslash}p{0.50\textwidth} @{}}
\toprule
Paper result & Lean module & Kernel-checked declaration(s) \\
\midrule
Definition~\ref{def:three-regions} & \texttt{Defs}, \texttt{SelectedEnd}, \texttt{MaximumPrinciple}, \texttt{TrappedRegion} & \texttt{IsOutermostFutureMOTSP3}, \texttt{SelectedEndRegion}, \texttt{WeakOuterDomain}, \texttt{futureOuterTrappedRegionP3}, \texttt{selectedTrappedRegion}, \texttt{localTrappedRegion} \\
Theorem~\ref{thm:main} & \texttt{Main} & \texttt{exists\us vacuum\us counterexample\us with\us local\us frontier}, \texttt{exists\us pure\us vacuum\us outermost\us mots\us violating\us penrose\us inequality} \\
Corollary~\ref{cor:refutation} & \texttt{Main} & \texttt{pure\us vacuum\us apparent\us horizon\us penrose\us conjecture\us false} \\
Proposition~\ref{prop:vacuum-ode} & \texttt{AxisymmetricLift} & \texttt{satisfiesVacuumConstraints3\us axisymmetric} \\
Proposition~\ref{prop:modified-mass} & \texttt{AxisymmetricLift} & \texttt{axHawkingMass}, \texttt{hasDerivAt\us axHawkingMass} \\
Section~\ref{sec:control} (\eqref{eq:S-outer}--\eqref{eq:S-inner}) & \texttt{AxisymmetricVacuumODE} & \texttt{axSCtrl}, \texttt{axSCtrl\us eq\us outer\us tail}, \texttt{axSCtrl\us eq\us inner\us tail}, \texttt{axState\us zero} \\
Proposition~\ref{prop:tail-tube} & \texttt{AxisymmetricVacuumODE} & \texttt{unified\us tail\us invariant\us tube} \\
Proposition~\ref{prop:global-af} & \texttt{AxisymmetricVacuumODE}, \texttt{AxisymmetricSurfaceAndAF}, \texttt{ConformalGeometry} & \texttt{ax\us satisfiesVacuumODE}, \texttt{axADM\us pos\us and\us bound}, \texttt{isCompleteTwoEndedAFVacuumData3\us axisymmetric}, \texttt{ax\us isCompleteTwoEndedAFVacuumData3}, \texttt{isGeodesicallyCompleteP3\us conformalMetric3} \\
Lemma~\ref{lem:graph-eq} & \texttt{GraphEquation}, \texttt{AxisymmetricSurfaceAndAF} & \texttt{ax\us trace\us formula}, \texttt{ax\us expansion\us test}, \texttt{meanCurvature3\us axisymmetricDefiningFn}, \texttt{surfaceTrace3\us axisymmetricDefiningFn} \\
Proposition~\ref{prop:contraction} & \texttt{PoleIntegral}, \texttt{GraphFixedPoint} & \texttt{Pole.slopeH\us diff}, \texttt{Pole.shiftH\us diff}, \texttt{Pole.exists\us fixed}, \texttt{Pole.update\us diff}, \texttt{Pole.applyUpdate} \\
Proposition~\ref{prop:pole-reg} & \texttt{GraphFlux}, \texttt{GraphSmoothMap}, \texttt{PoleAverage}, \texttt{PoleRegularity}, \texttt{GraphSolution} & \texttt{Pole.velocity\us flux\us deriv}, \texttt{Pole.graph\us smooth\us of\us weighted}, \texttt{Pole.avg\us smooth}, \texttt{Pole.weighted\us smooth\us succ}, \texttt{Pole.recover\us slope}, \texttt{Pole.velocity\us smooth}, \texttt{exists\us ax\us graph} \\
Proposition~\ref{prop:max-principle} & \texttt{MaximumPrinciple} & \texttt{futureOuterExpansion3\us conformal\us le\us of\us local\us max}, \texttt{WeakOuterDomain.le\us of\us barrier} \\
Theorem~\ref{thm:outermost} & \texttt{OutermostMOTSFoliation}, \texttt{TrappedRegion}, \texttt{SelectedEnd} & \texttt{ax\us round\us confinement}, \texttt{SolvesAxGraph.confinement}, \texttt{SolvesAxGraph.outermost}, \texttt{SolvesAxGraph.selected}, \texttt{outermost\us of\us local\us confinement} \\
Proposition~\ref{prop:area-proj} & \texttt{SphereMeasure}, \texttt{AxisymmetricSurfaceAndAF} & \texttt{euclideanHausdorffMeasure\us sphere3}, \texttt{euclideanHausdorffMeasure\us boundingSurface\us ge}, \texttt{riemannianSurfaceAreaP3\us axisymmetric\us lower\us bound} \\
Theorem~\ref{thm:area-surplus} & \texttt{HorizonArea} & \texttt{SolvesAxGraph.area\us lower}, \texttt{SolvesAxGraph.area\us surplus} \\
Proposition~\ref{prop:tube-sound} & \texttt{IntervalComparison}, \texttt{PolynomialEnclosure}, \texttt{IntervalQueries} & \texttt{Enclosure.no\us first\us contact}, \texttt{Enclosure.signed\us row\us bound}, \texttt{Enclosure.Segment.Valid.propagate}, \texttt{Enclosure.Reaches.sound}, \texttt{Enclosure.Covered.sound}, \texttt{VacuumIntervalCertificate.sound} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Independent Certificate Replay, Cross-Checks, and Trust Boundary}\label{sec:cert-replay}

The ancillary directory \code{anc/} of this submission contains exact byte-for-byte copies of the two verifier scripts from \code{certificates/vacuum-apparent-horizon-penrose/} at commit \nolinkurl{9ef329dfa7bb9b621df6747d41d3a1dd683ca198} (Git tree SHA \nolinkurl{2f4ec3c970dc11f4577bf10a6498ed64ce7e3ed3}; the companion documentation \code{README.md} referenced in the header comment of \code{anc/verify.py} resides in that same pinned repository directory):
\begin{itemize}[leftmargin=1.8em]
  \item \code{anc/verify.py} (SHA-256: \nolinkurl{22c7ba2d3e7d5243166c6372bca74e1e3bf5d2aeb061e2cb3ae5508562052d7d}),
  \item \code{anc/dyadic.py} (SHA-256: \nolinkurl{69a54833253da565d4b262e024ab7aa986362fdf65143cf253a646282b8ad699}).
\end{itemize}
Neither script contains any \code{assert} statement or \code{\us\us debug\us\us}-gated check, so all acceptance checks remain active under \code{python3 -E -B -O} and reject invalid certificates with non-zero exit status.
Running both positive engines and all three negative tamper tests via
\begin{quote}\footnotesize\ttfamily\raggedright
python3 -E -B -O tools/verify\_certificates.py \textbackslash\\
\hspace*{2em}certificates/vacuum-apparent-horizon-penrose -{}-tier all\\
python3 -E -B -O anc/verify.py -{}-dyadic
\end{quote}
produces the verified outcomes summarized below:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Arb $160$-bit ball replay} (\code{python3 -E -B -O anc/verify.py}): accepts $1{,}200$ inward segments ($0 \to -3$, terminal $2M + 10^{-4}/r \in 0.397617145 \pm 4.62 \times 10^{-10} < 0.4$) and $1{,}146$ outward segments ($0 \to 7/2$, terminal $2M + 10^{-4}/r \in 0.38550085 \pm 5.04 \times 10^{-9} < 0.38551$), certifying $\partial_\rho G_{\mathrm{loc}} > 0$ and $T_{\mathrm{loc}} \ge 3.25024 > 0$ across the full collar $[-0.411, -0.4]$, $\partial_\rho G_{\mathrm{loc}} \in [0.92514, 1.14456]$ (within $1 \pm 3/20$) and $|\partial_v G_{\mathrm{loc}}| \le 0.16668 < 17/100$ on the graph band $[-0.411, -0.407]$, and maximum seed residual $\le 5.6626 \times 10^{-7} < 1/1500000$.
  \item \emph{Pure-Python $2^{-192}$ dyadic integer replay} (\code{python3 -E -B -O anc/verify.py -{}-dyadic}): accepts $1{,}188$ inward segments (terminal $2M + 10^{-4}/r \in [0.3976171445, 0.3976171449] < 0.4$) and $1{,}141$ outward segments (terminal $2M + 10^{-4}/r \in [0.3855008449, 0.3855008475] < 0.38551$), certifying $\partial_\rho G_{\mathrm{loc}} > 0$ and $T_{\mathrm{loc}} \ge 3.25039 > 0$ across the full collar $[-0.411, -0.4]$, $\partial_\rho G_{\mathrm{loc}} \in [0.92555, 1.14448]$ and $|\partial_v G_{\mathrm{loc}}| \le 0.16623 < 17/100$ on the graph band $[-0.411, -0.407]$, and maximum seed residual $\le 5.6626 \times 10^{-7} < 1/1500000$.
  \item \emph{Negative tamper checks}: \code{-{}-tamper-face} (setting the first component's terminal error radius $B_0 = A_0$) fails with \code{Verification failed: affine face margin}; \code{-{}-tamper-mass} (tightening the outer entry cap to $96/250 = 0.384$) fails with \code{Verification failed: entry mass}; and \code{-{}-tamper-profile} (displacing $f_0$ by $10^{-4}$ while keeping its derivatives fixed) fails with \code{Verification failed: MOTS residual}.
\end{itemize}

To guard against formula-translation discrepancies between Lean~4 and Python across the ODE right-hand side, the collar graph functions, and the polynomial seed, both \code{spot\us check\us rational\us points()} in \code{anc/verify.py} and the kernel-checked \code{example} at the end of \code{IntervalQueries.lean} independently evaluate the exact rational points listed in Table~\ref{tab:spot-checks}.

\begin{table}[ht]
\centering
\caption{Exact rational cross-check points evaluated as exact rational identities inside the Lean~4 kernel (\code{IntervalQueries.lean}) and interval cross-checked (tolerance $< 10^{-40}$) by \code{spot\us check\us rational\us points()} in \code{anc/verify.py}.}
\label{tab:spot-checks}
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.23\textwidth} >{\raggedright\arraybackslash}p{0.31\textwidth} >{\raggedright\arraybackslash}p{0.40\textwidth} @{}}
\toprule
Expression & Evaluation point & Exact rational value \\
\midrule
$F(\rho, y)$ & $\rho = 0$, $y = (\frac{3}{20}, 0, 5, 15, -\frac{1}{2})$ & $(0,\, \frac{215}{24},\, -50,\, \frac{50}{3},\, -5)$ \\
$F(\rho, y)$ & $\rho = 1$, $y = (2, \frac{1}{2}, 1, 3, -\frac{5}{2})$ & $(\frac{1}{2},\, -\frac{484669}{10000},\, -\frac{16929}{5000},\, -\frac{837}{125},\, -\frac{27579}{10000})$ \\
$F(\rho, y)$ & $\rho = -\frac{2}{5}$, $y = (\frac{2}{5}, -\frac{1}{2}, 2, 4, \frac{5}{2})$ & $(-\frac{1}{2},\, -\frac{1235349}{50000},\, \frac{16929}{500},\, \frac{27909}{500},\, -\frac{27579}{2000})$ \\
$(G_{\mathrm{loc}}, T_{\mathrm{loc}})$ & $y = (\frac{2}{5}, -\frac{1}{2}, 2, 4, \frac{5}{2})$, $u = \frac{4}{5}$, $v = \frac{1}{2}$ & $(-\frac{5816851}{2500000},\, -\frac{4535601}{781250})$ \\
$(f_0, f_0', L f_0)$ & $u = \frac{1}{2}$ & $(-\frac{26149543541}{64000000000},\, -\frac{21316651}{16000000000},\, -\frac{20348671}{32000000000})$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Explicit trust boundary.}
The Lean~4 kernel verifies the complete deduction from the premise \code{VacuumIntervalCertificate} to the formalized headline counterexample statements in \code{Main.lean} (Theorem~\ref{thm:main} and Corollary~\ref{cor:refutation})---including the vacuum constraints, completeness, two-ended asymptotic flatness, ADM limits, smooth defining function and pole-regular MOTS existence, non-axisymmetric global outermostness, and the five-percent area surplus---without any proof term for \code{VacuumIntervalCertificate} inside Lean.
The truth of \code{VacuumIntervalCertificate} rests on the ancillary Python implementation (\code{anc/verify.py} and \code{anc/dyadic.py}), its translation of the explicit rational formulas (cross-checked at the five points of Table~\ref{tab:spot-checks}), the Taylor-remainder and mean-value estimates of Section~\ref{sec:verifier-method}, and the Python runtime (and \code{python-flint}/Arb for the first engine).
Running two independent arithmetic backends guards against arithmetic bugs, while both backends share the high-level translation and subdivision logic in \code{anc/verify.py}, which is compact ($436$ lines) and directly auditable.

\FloatBarrier

{\raggedright
\bibliographystyle{plain}
\bibliography{references}

@article{Penrose1973,
  author  = {Roger Penrose},
  title   = {Naked singularities},
  journal = {Annals of the New York Academy of Sciences},
  volume  = {224},
  number  = {1},
  year    = {1973},
  pages   = {125--134},
  doi     = {10.1111/j.1749-6632.1973.tb41447.x},
  note    = {doi:10.1111/j.1749-6632.1973.tb41447.x},
}

@article{HuiskenIlmanen2001,
  author  = {Gerhard Huisken and Tom Ilmanen},
  title   = {The inverse mean curvature flow and the {R}iemannian {P}enrose inequality},
  journal = {Journal of Differential Geometry},
  volume  = {59},
  number  = {3},
  year    = {2001},
  pages   = {353--437},
  doi     = {10.4310/jdg/1090349447},
  note    = {doi:10.4310/jdg/1090349447},
}

@article{Bray2001,
  author  = {Hubert L. Bray},
  title   = {Proof of the {R}iemannian {P}enrose inequality using the positive mass theorem},
  journal = {Journal of Differential Geometry},
  volume  = {59},
  number  = {2},
  year    = {2001},
  pages   = {177--267},
  doi     = {10.4310/jdg/1090349428},
  note    = {doi:10.4310/jdg/1090349428},
}

@article{KarkowskiKocSwierczynski1994,
  author  = {Janusz Karkowski and Piotr Koc and Zdobys{\l}aw {\'S}wierczy{\'n}ski},
  title   = {Penrose inequality for gravitational waves},
  journal = {Classical and Quantum Gravity},
  volume  = {11},
  number  = {6},
  year    = {1994},
  pages   = {1535--1538},
  doi     = {10.1088/0264-9381/11/6/017},
  note    = {doi:10.1088/0264-9381/11/6/017, arXiv:gr-qc/9312003},
}

@article{BenDov2004,
  author  = {Ishai Ben-Dov},
  title   = {Penrose inequality and apparent horizons},
  journal = {Physical Review D},
  volume  = {70},
  number  = {12},
  year    = {2004},
  pages   = {124031},
  doi     = {10.1103/PhysRevD.70.124031},
  note    = {doi:10.1103/PhysRevD.70.124031, arXiv:gr-qc/0408066v2},
}

@article{KarkowskiMalec2005,
  author  = {Janusz Karkowski and Edward Malec},
  title   = {The general {P}enrose inequality: lessons from numerical evidence},
  journal = {Acta Physica Polonica B},
  volume  = {36},
  year    = {2005},
  pages   = {59--74},
  note    = {arXiv:gr-qc/0412100v2},
}

@article{AnderssonMetzger2009,
  author  = {Lars Andersson and Jan Metzger},
  title   = {The area of horizons and the trapped region},
  journal = {Communications in Mathematical Physics},
  volume  = {290},
  number  = {3},
  year    = {2009},
  pages   = {941--972},
  doi     = {10.1007/s00220-008-0723-y},
  note    = {doi:10.1007/s00220-008-0723-y, arXiv:0708.4252v3},
}

@article{Mars2009,
  author  = {Marc Mars},
  title   = {Present status of the {P}enrose inequality},
  journal = {Classical and Quantum Gravity},
  volume  = {26},
  number  = {19},
  year    = {2009},
  pages   = {193001},
  doi     = {10.1088/0264-9381/26/19/193001},
  note    = {doi:10.1088/0264-9381/26/19/193001, arXiv:0906.5566v1},
}

@article{CarrascoMars2010,
  author  = {Alberto Carrasco and Marc Mars},
  title   = {A counterexample to a recent version of the {P}enrose conjecture},
  journal = {Classical and Quantum Gravity},
  volume  = {27},
  number  = {6},
  year    = {2010},
  pages   = {062001},
  doi     = {10.1088/0264-9381/27/6/062001},
  note    = {doi:10.1088/0264-9381/27/6/062001, arXiv:0911.0883v2},
}

@article{CabreraPachecoWolff2024,
  author  = {{Cabrera Pacheco}, Armando J. and Wolff, Markus},
  title   = {Families of non time-symmetric initial data sets and {P}enrose-like energy inequalities},
  journal = {Journal of Mathematical Physics},
  volume  = {65},
  number  = {7},
  year    = {2024},
  pages   = {072501},
  doi     = {10.1063/5.0209344},
  note    = {doi:10.1063/5.0209344, arXiv:2310.13547v1},
}

@misc{Xu2025,
  author       = {Da Xu},
  title        = {The spacetime {P}enrose inequality: conditional results for stable {MOTS} and general trapped surfaces},
  year         = {2025},
  howpublished = {Preprint, arXiv:2512.04137v5},
  url          = {https://arxiv.org/abs/2512.04137},
}

@misc{TruthMinesPenrose2026,
  author       = {{Truth Mines Contributors}},
  title        = {\texttt{TruthMines/VacuumApparentHorizonPenrose} and \texttt{certificates/vacuum-apparent-horizon-penrose}},
  year         = {2026},
  howpublished = {Pinned commit \nolinkurl{9ef329dfa7bb9b621df6747d41d3a1dd683ca198}, \url{https://github.com/tomato414941/truth-mines/tree/9ef329dfa7bb9b621df6747d41d3a1dd683ca198/TruthMines/VacuumApparentHorizonPenrose}},
  url          = {https://github.com/tomato414941/truth-mines/tree/9ef329dfa7bb9b621df6747d41d3a1dd683ca198/TruthMines/VacuumApparentHorizonPenrose},
}
}

\end{document}